\PassOptionsToPackage{unicode}{hyperref}
\PassOptionsToPackage{hyphens}{url}
\documentclass[
  11pt,
]{article}
\usepackage{amsmath,amssymb}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{textcomp} 
\else 
  \usepackage{unicode-math} 
  \defaultfontfeatures{Scale=MatchLowercase}
  \defaultfontfeatures[\rmfamily]{Ligatures=TeX,Scale=1}
\fi
\usepackage{lmodern}
\ifPDFTeX\else
\fi
\IfFileExists{upquote.sty}{\usepackage{upquote}}{}
\IfFileExists{microtype.sty}{
  \usepackage[]{microtype}
  \UseMicrotypeSet[protrusion]{basicmath} 
}{}
\makeatletter
\@ifundefined{KOMAClassName}{
  \IfFileExists{parskip.sty}{%
    \usepackage{parskip}
  }{
    \setlength{\parindent}{0pt}
    \setlength{\parskip}{6pt plus 2pt minus 1pt}}
}{
  \KOMAoptions{parskip=half}}
\makeatother
\usepackage{xcolor}
\usepackage[margin=22mm]{geometry}
\usepackage{longtable,booktabs,array}
\usepackage{calc} 
\usepackage{etoolbox}
\makeatletter
\patchcmd\longtable{\par}{\if@noskipsec\mbox{}\fi\par}{}{}
\makeatother
\IfFileExists{footnotehyper.sty}{\usepackage{footnotehyper}}{\usepackage{footnote}}
\makesavenoteenv{longtable}
\ifLuaTeX
\usepackage[bidi=basic]{babel}
\else
\usepackage[bidi=default]{babel}
\fi
\babelprovide[main,import]{english}
\ifPDFTeX
\else
\babelfont{rm}[]{STIX}
\fi

\def\languageshorthands#1{}
\usepackage{amsmath,amssymb,mathtools}
\usepackage{fancyhdr}
\allowdisplaybreaks[2]
\usepackage{microtype}

\ifPDFTeX
\DeclareUnicodeCharacter{03B7}{\ensuremath{\eta}}
\DeclareUnicodeCharacter{03B5}{\ensuremath{\varepsilon}}
\DeclareUnicodeCharacter{03BB}{\ensuremath{\lambda}}
\DeclareUnicodeCharacter{00B2}{\ensuremath{^{2}}}
\DeclareUnicodeCharacter{00B3}{\ensuremath{^{3}}}
\DeclareUnicodeCharacter{2265}{\ensuremath{\geq}}
\DeclareUnicodeCharacter{2264}{\ensuremath{\leq}}
\DeclareUnicodeCharacter{2212}{\ensuremath{-}}
\DeclareUnicodeCharacter{00B1}{\ensuremath{\pm}}
\DeclareUnicodeCharacter{2192}{\ensuremath{\to}}
\DeclareUnicodeCharacter{2208}{\ensuremath{\in}}
\DeclareUnicodeCharacter{25A1}{\ensuremath{\square}}
\fi
\ifLuaTeX
  \usepackage{selnolig}  
\fi
\usepackage{bookmark}
\IfFileExists{xurl.sty}{\usepackage{xurl}}{} 
\hypersetup{
  pdftitle={Global equal-weight asymptotics of normalized Lorentzian 10j integrals},
  pdfauthor={Atsuo Sadahiro},
  pdflang={en},
  hidelinks,
  pdfcreator={LaTeX via pandoc}}

\title{Global equal-weight asymptotics of normalized Lorentzian 10j
integrals}
\usepackage{etoolbox}
\makeatletter
\providecommand{\subtitle}[1]{
  \apptocmd{\@title}{\par {\large #1 \par}}{}{}
}
\makeatother
\subtitle{Revision of hexagon:2612.00603}
\author{Atsuo Sadahiro}
\date{7 December 2026}

\begin{document}
\maketitle

\textbf{Version 2 manuscript --- 7 December 2026.} The author has
approved the scientific scope and the preparation of this revision.
Separate-session AI review has been performed; external human expert
peer review has not been performed. Historical priority is not
established.

\subsection{Abstract}\label{abstract}

We develop a candidate global asymptotic theorem for the anchored
Lorentzian complete-graph integral on hyperbolic three-space with five
vertices and ten normalized spherical kernels. For labels \(n+r_e\),
with \(|r_e|\leq1/4\), the internally integrated proof gives
\(A(n,r)=\kappa^4n^{-12}(C_*+O(n^{-\omega}))\), with \(0<C_*<\infty\)
and some \(\omega>0\), uniformly in the offsets. The argument separates
partial collisions, the region at infinity and distinct stationary
configurations. Column-scaled oscillatory estimates and a hierarchical
decomposition control partial collisions; distance-tree estimates and
finite/boundary mixed matrices control the noncompact exterior. A rank
lower bound at distinct critical points gives separated-region
estimates. Dyadic summation yields the flat coefficient, whose
positivity follows from a Gaussian Fourier representation and a regular
zero of the closure map. The proof does not require a total-variation
tangent-density theorem. In the conventional sine-over-sinh
normalization the power is \(-2\), as previously predicted by Baez,
Christensen and Egan. The contribution considered here is a proof of the
global estimate with a uniform power remainder, not a new prediction of
the exponent. Separate-session AI review is recorded; independent human
expert review and historical priority remain unconfirmed.

\textbf{Version relationship.} Version 1 (6 December 2026) treated
regional collision estimates and a stronger local tangent-density
statement. This revision focuses on the full unweighted signed integral,
explicitly outside the scope of version 1. The former regional
statements remain identifiable in the historical version; they are not
all restated or recertified here. In particular the local
total-variation theorem is not a premise of the proof below. This
revised manuscript is a replacement text focused on the global theorem,
not a compilation or re-certification of all results in version 1.

\subsection{1. Definitions, conventions, and the exact scope of the
candidate}\label{definitions-conventions-and-the-exact-scope-of-the-candidate}

Let \(H^3\) have curvature \(-1\), and let \(d\) and \(d\mathrm{vol}\)
denote its distance and volume. Fix \(X_5=o\). Write
\(d_{ij}=d(X_i,X_j)\), \(\Delta=\max d_{ij}\),
\(E=(\sum_{i<j}d_{ij}^2)^{1/2}\). Fix \(\kappa>0\), and assume
\(n\ge1\), \(\rho_{ij}=n+r_{ij}\), \(|r_{ij}|\le1/4\). Define

\[
 \phi_\rho(s)=\frac{\sin(\rho s)}{\rho\sinh s},\qquad \phi_\rho(0)=1,
 \quad A(n,r)=\kappa^4\int_{(H^3)^4}\prod_{i<j}\phi_{\rho_{ij}}(d_{ij})\,d\mathrm{vol}^4.
\]

The measure multiplier \(\kappa\) is held fixed, not chosen by a
physical normalization argument. We use auxiliary smooth cutoffs only in
proofs. Choose a smooth nonincreasing \(\chi\) equal to 1 on \([0,1]\)
and 0 on \([2,\infty)\), and write \(\chi_R=\chi(E/R)\). No cutoff
remains in the definition of \(A\).

Orient the edges of \(K_5\) arbitrarily, let \(\nu=d\sigma/(4\pi)\) on
\(S^2\), and define the closure map \(C:(S^2)^{10}\to\mathbb R^{12}\) by
the four non-anchor vertex divergences of the ten unit edge vectors.
Write \(\mu=\operatorname{pushforward}_C(\nu^{10})\),
\(\mu_S(B)=S^{12}\mu(B/S)\). The proposed coefficient \(C_*\) is defined
by the convergent dyadic shell series in Section 4A below. It agrees
with the earlier \(C_0=(2\pi)^{12}p_0\) if the earlier tangent-density
theorem is assumed. No ordinary absolute convergence of the unweighted
flat sinc integral is asserted.

\subsubsection{Relationship to previous
work}\label{relationship-to-previous-work}

Baez, Christensen and Egan {[}1, §3 and §6, equations (43)--(44) and
Conjecture 3{]} introduced the relevant degenerate-network formulation
and predicted the equal-weight Lorentzian power in their normalization;
their equal-label numerical comparison is on printed p. 22. Freidel and
Louapre {[}2, §IV, equations (124) and (136){]} analyze the spherical
SU(2) 10j integral and its degenerate limit. Barrett and Steele {[}3,
§4, equations (47)--(48){]} give the anchored Lorentzian oscillatory
representation and discuss its stationary configurations. Absolute
finiteness and the spanning-tree majorant technique are prior results,
including Christensen {[}4{]}. These constructions and methods are not
claimed as new. The narrower point at issue here is a global
equal-leading-label estimate with a remainder uniform in bounded
additive offsets, including the noncompact and partially collapsed
regions. The normalization conversion is given explicitly in Corollary
5.2.

Version 1 {[}5{]} gave regional results and explicitly left the full
unweighted asymptotic outside its scope. The present proof is
constructed without invoking its stronger tangent-density assertion. The
same mathematical integral and measure convention are retained. A
targeted comparison of the cited primary texts found no identical
theorem in the inspected sections; this is not an exhaustive historical
priority determination. The general unequal-leading-label problem, sharp
flat cutoff convergence and a physical source normalization are not
claimed.

\subsection{2. Internally supplied analytic inputs and audit
boundaries}\label{internally-supplied-analytic-inputs-and-audit-boundaries}

The original A is optional; B and C have internal proofs in Appendices B
and C, and the determinant, flat classification, distinct-critical rank
and separated estimates have internal proofs in Appendix D. PREP47
contains separate AI review reports for B--D and a primary-agent report
on the scalar core and global assembly. No external expert review
receipt or formal proof certificate is claimed. All statements below are
uniform in the stated bounded offsets and in the indicated fixed
families of smooth cutoffs. For a cutoff family, the relevant rescaled
derivatives must have the uniform bounds specified in the corresponding
module. No assertion is made for arbitrary high-frequency or sharp
cutoffs.

\textbf{Original A (optional, not used below).} The earlier draft
assumed a positive quantitative total-variation tangent density at the
zero closure value, together with core transfer. This revision proves
the scalar core estimate from B, the separated estimate in Section 4 and
the elementary normal-coordinate comparison, without assuming that
tangent-density statement. The original A remains a separate, unaudited
stronger theorem. Neither its pointwise density assertions nor its
total-variation rate are claimed in this revision. The labels B and C
are retained to identify the original source modules.

\textbf{B (finite-radius collision shells; proved internally in Appendix
B).} On a smooth annulus \(E\asymp\eta\) with \(0<\eta\le T\) and a
smooth near-collision multiplier supported where the shortest distance
is at most a fixed multiple of \(\epsilon\eta\), \[
 |A_{\mathrm{near}}(n,\eta,\epsilon)|\le C_T n^{-12}\epsilon(1+|\log\epsilon|)^2.
\] The multiplier is obtained from fixed-shape distance cutoffs and the
finite hierarchical partition. It includes the near part of the
complementary product of the ten distance separation cutoffs. The
antecedents are PREP17--19; Appendix B rederives the estimate, including
the uniform averaged mixed-Hessian margins, amplitude derivatives,
hierarchical localization and volume accounting. The estimate is for the
signed integral, not its absolute mass. It applies to the smooth
distance cutoff class proved there.

\textbf{C (global exterior estimates; internal proof in Appendix C).}
For \(R\ge\sqrt{10}\), \[
 |A(n,r)-A_{\chi_R}(n,r)|\le C n^{-12}(1+R/\sqrt{10})e^{-R/(2\sqrt{10})}.
\] For \(R\ge4\) put \(w_R=\chi_R(1-\chi_4)\),
\(\tau_t=1-\prod_e f(d_e/t)\), where \(f=0\) on \([0,1]\), \(f=1\) on
\([2,\infty)\), and \(0\le f\le1\) is smooth. For small fixed \(t_0>0\)
and \(0<t\le t_0\), \[
 |A_{w_R\tau_t}(n,r)|\le Cn^{-12}t(1+|\log t|)^2.
\] Constants are independent of \(n,R,t,r\). Appendix C rederives the
estimates from the local lemma and bounded-cluster geometry of Appendix
B, the distance-tree count and explicit endpoint and boundary mixed
matrices. It includes the fixed distance-gap cover with noncompact
signed estimates for all five partial-collision types and the
all-separated case. Absolute integrability is proved in C.1. The
antecedents are PREP21--27 and PREP38.

\textbf{D (distinct critical points and separated estimates; internal
proof in Appendix D).} All 24 balanced collinear sign patterns have a
nonzero interior quotient determinant at every positive gap. The flat
distinct critical points are collinear. Every hyperbolic distinct
critical point has anchored Hessian rank at least six. The full-span
stationary existence question is not decided. A semialgebraic
quantitative margin and localized oscillatory estimates give the bounds
of Section 4. The determinant table is explicitly included in Appendix D
and exactly checked by the companion forest-polynomial code; the finite
checks of the other algebraic fixtures do not constitute an analytic
proof checker.

\subsection{3. Distinct-stationary-point
lemma}\label{distinct-stationary-point-lemma}

\textbf{Lemma 3.1 (internal candidate).} At every critical point of the
anchored signed distance phase with five distinct vertices, the
twelve-dimensional real Hessian has rank at least six, in both the
Euclidean and hyperbolic models. All distinct flat critical points are
collinear. See Appendix D.1--D.3 for the complete internal argument,
including the finite polynomial identities at arbitrary positive gaps
and the direct diagonal-stress argument in the full-span hyperbolic
case. No assertion of existence or exclusion of full-span hyperbolic
stationary points is needed.

\subsection{4. Separated-region
estimates}\label{separated-region-estimates}

For a bounded physical annulus E comparable to η, put λ=nη. For all
distances at least εη, the separated estimate is

\[
 |A_{\mathrm{sep}}(n,\eta,\epsilon)|\le C_T n^{-12}\epsilon^{-P_0}\lambda^{-1}.
\]

For the exterior domain and cutoffs of Section 2 with 2R≤log(1/t), the
separated exterior estimate is

\[
 |A_{w_R(1-\tau_t)}(n,r)|\le C n^{-13}t^{-P}.
\]

Both follow from Appendix D.4, where the gradient-or-six-minor margin is
shown to admit a reciprocal-power bound and the six-direction
oscillatory gain is obtained by the squared-difference method on convex
cells with uniform averaged Hessian margin. The finite exponents
P\_0,P≥1 are existence exponents; no numerical quantifier elimination or
value of either exponent is claimed. The amplitudes belong to the fixed
smooth cutoff classes, with bounded offsets, specified in the
appendices. No sharp cutoff claim is made.

\subsection{4A. The scalar core coefficient without a tangent-density
hypothesis}\label{a.-the-scalar-core-coefficient-without-a-tangent-density-hypothesis}

Set \(u_5=0\), \(E_0(u)^2=\sum_{i<j}|u_i-u_j|^2\), and
\(K(u)=\prod_{i<j}\operatorname{sinc}(|u_i-u_j|)\). For \(\lambda\ge1\)
and a smooth radial shell amplitude \(w\) supported in \([1,4]\), write
\(I_\lambda(w)=\int K(u)w(E_0(u)/\lambda)\,du\). The seminorm below uses
a fixed derivative order m at least as large as the orders required by
both Appendix B and Appendix D. It does not allow an arbitrary moving
high-frequency amplitude.

\textbf{Lemma 4A.1 (flat shell reduction).} Using Appendix B and the
finite-radius separated estimate of Section 4, there is
\(q=1/[2(P_0+1)]>0\) such that \[
 |I_\lambda(w)|\le C\|w\|_{C^m}\lambda^{-q}.
\]

\textbf{Proof.} Fix \(\lambda,\epsilon,w\) and let \(n\to\infty\), with
\(\eta=\lambda/n\), zero offsets and \(X_i=\exp_o(u_i/n)\). The physical
shell has support \(|u_i|\le4\lambda\). On this fixed bounded domain the
distance ratios, kernels and scaled volume densities converge pointwise
to their flat values and are bounded. In particular \(|\phi_n(d)|\le1\).
The near multiplier is \(1-\prod_e f(d_e/(\epsilon\eta))\), and the far
multiplier is its complement. Dominated convergence for each fixed
shell, with the uniform estimates B and Section 4, bounds the flat shell
by \[
 C\|w\|_{C^m}\{\epsilon(1+|\log\epsilon|)^2+\epsilon^{-P_0}\lambda^{-1}\}.
\] The uniform seminorm follows by normalizing the amplitude and
applying the stated fixed-order derivative bounds. Choosing
\(\epsilon=\epsilon_0\lambda^{-1/(P_0+1)}\) and absorbing the logarithm
in half of the positive exponent proves the lemma. No limit with
simultaneously unbounded \(\lambda\) is interchanged here. \(\square\)

\textbf{Lemma 4A.2 (common positive coefficient).} For the fixed plateau
\(\chi\), and also for the distance Gaussian \(W(t)=e^{-t^2/2}\), \[
 \int W(E_0(u)/S) K(u)\,du=C_*+O(S^{-q}),\qquad 0<C_*<\infty.
\] The coefficient is independent of the fixed smooth plateau chosen.

\textbf{Proof.} The partition \(1=\chi(E_0)+\sum_{j\ge0}\psi_j\), with
\(\psi_j=\chi(E_0/2^{j+1})-\chi(E_0/2^j)\), has shell scales
\(\lambda=2^j\). Define \(C_*\) to be the sum of the corresponding
signed integrals. Lemma 4A.1 makes this numerical series absolutely
summable. It is not an assertion of absolute integrability of \(K\). On
the fixed rescaled annulus, the needed derivatives of
\(\psi_j[W(E_0/S)-1]\) are bounded by a constant times
\(\min(1,(2^j/S)^2)\). For the Gaussian this follows by differentiating
\(e^{-z^2t^2/2}-1=-(z^2t^2/2)\int_0^1e^{-a z^2t^2/2}\,da\) when
\(z\le1\), and by exponential decay on \(1\le t\le4\) when \(z\ge1\).
For a plateau it follows from the constant region and compact support of
the derivatives. The bounded inner region contributes an error
\(O(S^{-2})\). Consequently the difference is bounded by \[
 C\left[S^{-2}+\sum_{j\ge0}2^{-jq}\min(1,(2^j/S)^2)\right]=O(S^{-q}).
\] Both weighted integrals are absolutely convergent before taking their
limits, so summation against the partition is justified.

For positivity use \(E_0^2=u^TQ u\), where
\(Q=(5I_4-\mathbf1\mathbf1^T)\otimes I_3\), \(\det Q=5^9\), and
\(Q^{-1}=(I_4+\mathbf1\mathbf1^T)\otimes I_3/5\). The normalized sphere
representation of each sinc, Fubini and the elementary Gaussian integral
give \[
 \int e^{-E_0^2/(2S^2)}K(u)\,du
 =(2\pi)^6 5^{-9/2} S^{12}
 \int e^{-S^2 C(\omega)^TQ^{-1}C(\omega)/2}\,d\nu^{10}(\omega).
\] The right hand side is nonnegative. A regular zero of the closure map
is supplied by the edge-disjoint Hamilton cycles \((5,1,2,3,4,5)\) and
\((5,2,4,1,3,5)\), with unit vectors respectively in the first and
second Cartesian directions, oriented along each cycle. At each vertex
the divergence vanishes. Remove one edge of each cycle to obtain trees A
and B. The 12 tangent variables consisting of the first direction on B,
and the second and third directions on A, have Jacobian minor
\(\operatorname{diag}(D_B,D_A,D_A)\), where the reduced tree incidence
determinants have absolute value one. On a sufficiently small product
neighborhood, keep the other eight tangent coordinates as parameters in
a fixed open set. The selected minor stays bounded away from zero, so
the inverse function theorem in the twelve selected coordinates,
followed by integration over those eight parameters with positive smooth
sphere density, gives \(\nu^{10}\{|C|\le1/S\}\ge cS^{-12}\) for
sufficiently large \(S\). Since \(\|Q^{-1}\|=1\), the displayed Gaussian
integral is bounded below by a strictly positive constant. Its finite
limit therefore satisfies \(C_*>0\). The same formula and its
boundedness imply \(\mu(B_\epsilon)\le C\epsilon^{12}\) for
\(0<\epsilon\le1\). This is a small-ball bound, not the original TV
tangent theorem. If the old TV theorem holds, both regularizations have
the same coefficient \((2\pi)^{12}p_0\) by Fourier normalization. The
proof does not require that theorem. \(\square\)

\textbf{Lemma 4A.3 (hyperbolic core transfer).} Uniformly in bounded
offsets, for \(1\le S\), \(2S\le n\), \[
 n^{12}\kappa^{-4} A_{\chi_{S/n}}(n,r)
 = C_*+O(S^{-q}+S^3/n+S^5/n^2+S^4/n^2).
\]

\textbf{Proof.} In normal coordinates \(X_i=\exp_o(u_i/n)\), both the
flat and physical cutoff supports lie in \(\max |u_i|\le2S\). The normal
metric bounds give \(t_e=|u_i-u_j|\le nd_e\le (1+CS^2/n^2)t_e\), with
volume factor \(1+O(S^2/n^2)\) after rescaling. With
\(f_e=\min(1,t_e^{-1})\), the kernel difference is bounded by
\(C(S/n+S^3/n^2) f_e\), using the derivative of sinc, bounded offsets,
and \(d/\sinh d=1+O(d^2)\). Both kernels are bounded by \(C f_e\). The
ten-factor telescoping estimate is integrable on the box: each of the
125 spanning trees contains four edges and each edge occurs 50 times.
Hölder expresses the product envelope using tree products with power
\(5/2\) on their four edges; leaf integration bounds the result by
\(C S^2\). The cutoff replacement costs \(O(S^2/n^2)\) times that same
envelope. Together with Lemma 4A.2 these are the stated errors.
\(\square\)

\subsection{5. Global theorem candidate and proof (internally
integrated)}\label{global-theorem-candidate-and-proof-internally-integrated}

\textbf{Theorem 5.1 (candidate, internal proof).} Under the definitions
and fixed smooth localization conventions of Sections 1--2, the
following is the proposed global conclusion, with the principal
estimates proved internally in Appendices B--D. The original TV tangent
hypothesis A is not needed. PREP47 records the scope and limitations of
the completed AI proof review; external expert review remains pending.
Uniformly for \(|r_{ij}|\le1/4\), \[
 A(n,r)=\kappa^4 n^{-12}\{C_*+O(n^{-\omega})\},\qquad 0<C_*<\infty,
 \quad\omega=\min\{1/[8(P_0+1)],1/(32P)\}>0.
\]

\textbf{Proof.} Choose \(S=n^{1/4}\). Lemma 4A.3 gives the scaled core
error \(O(n^{-q/4})\). On dyadic annuli up to the fixed physical plateau
\(\chi_4\), apply B and Section 4 with the same
\(\epsilon=\epsilon_0\lambda^{-1/(P_0+1)}\) as in Lemma 4A.1. All
endpoint shell weights have uniformly bounded fixed-order rescaled
derivatives. The scaled shell estimates sum to \(O(S^{-q})\). Thus
\(n^{12}\kappa^{-4}A_{\chi_4}=C_*+O(n^{-q/4})\).

For the exterior choose \(a=1/(2P)\), \(t=n^{-a}\), \(R=(a/2)\log n\).
For all sufficiently large \(n\), we have \(R\ge8\), hence \(\chi_R=1\)
on the support of \(\chi_4\). The four multipliers \[
 \chi_4,\quad w_R\tau_t,\quad w_R(1-\tau_t),\quad 1-\chi_R
\] sum exactly to one. The second scaled contribution is
\(O(n^{-a}(1+\log n)^2)\) by C, the third is
\(O(n^{-1+aP})=O(n^{-1/2})\) by Section 4, and the last is
\(O((1+\log n)n^{-a/(4\sqrt{10})})=O(n^{-a/16})\) by C. These estimates
give the stated exponent. All limits are uniform in the bounded offsets.
\(\square\)

\textbf{Corollary 5.2 (normalization and eventual positivity; subject to
Theorem 5.1).} Define \(I_{\mathrm{BCE}}(n,r)\) with the sine-over-sinh
kernel and the factor \((2\pi^2)^{-1}\) in each of the four hyperbolic
volume measures, as in {[}1, equations (43)--(44){]}. Then \[
 I_{\mathrm{BCE}}(n,r)=(2\pi^2\kappa)^{-4}\left(\prod_e(n+r_e)\right)A(n,r).
\] Consequently, uniformly for the stated offsets, \[
 I_{\mathrm{BCE}}(n,r)=(2\pi^2)^{-4}n^{-2}\{C_*+O(n^{-\omega})\}.
\] Indeed, the ten-factor product is \(n^{10}(1+O(n^{-1}))\) uniformly,
and the exponent in Theorem 5.1 is less than one. Since \(C_*>0\), both
normalized and BCE integrals are strictly positive for all sufficiently
large \(n\), uniformly in the offsets. The result concerns the
equal-leading-label case and the specified smooth definition of the flat
coefficient; it does not prove all cases of Conjecture 3, nor certify
its numerical coefficient or an unweighted sharp flat integral.

\subsection{6. Limitations, provenance and
reproducibility}\label{limitations-provenance-and-reproducibility}

The proof of the scalar coefficient uses signed dyadic shell summation,
not absolute convergence of the flat sinc integral. The stronger local
tangent-density theorem of version 1 is not used. Appendices B, C and D
supply the finite-radius collision, noncompact exterior and
distinct-configuration estimates, respectively. The full-span hyperbolic
stationary existence question is not required for the argument. No
numerical value of the final coefficient or numerical convergence
exponent is certified, and the proof does not cover general
unequal-leading labels, a physical regulator, absolute source
normalization, a coupled vertex theorem or spacetime dynamics.

The underlying integration draft v0.5.1 records separate-session AI
mathematical reviews of Appendices B--D and a review of the core and
global assembly. The present editorial revision preserves the reviewed
analytic proof sections. The computational certificates concern selected
algebraic and combinatorial components only; they are not formal
verification of the analysis. No independent human expert review receipt
has been obtained. The full review archive has not been independently
replayed in the present editorial stage. Historical priority is
unconfirmed.

\textbf{AI-use disclosure (primarily AI-generated text).} OpenAI ChatGPT
was used extensively for mathematical exploration, formulation, proof
development, finite verification, literature comparison, and manuscript
preparation and revision. Python was used for selected exact arithmetic
and reproducibility checks. The author has reviewed the claims,
limitations, and parts of the proofs, considers the work reasonably
correct and meaningful, and accepts responsibility for its scientific
content. Separate-session AI review is not independent human expert peer
review; no external expert peer review has been performed.

\textbf{Funding and competing interests.} No research funding or
competing interests are declared by the author.

\textbf{License.} The author has approved release under the Creative
Commons Attribution 4.0 International license (CC BY 4.0).

\textbf{Reproducibility.} The source manuscript and selected exact
arithmetic certificates have been preserved. No new public repository or
DOI for this revision is asserted here.

\subsection{Appendix B. Finite-radius partial-collision shell estimate
(internal
rederivation)}\label{appendix-b.-finite-radius-partial-collision-shell-estimate-internal-rederivation}

This appendix supplies the formerly assumed estimate B for the
particular smooth distance cutoffs used in the proof. It does not
address the unbounded-radius estimates C. The constants in this appendix
may depend on a fixed finite upper bound for the physical diameter, on
the fixed cutoff functions, and on fixed comparison thresholds. They do
not depend on the internal collision ratios, the shell radius or n. The
argument is an internal proof rederivation, not an independent review
receipt.

\subsubsection{B.1. Geometry, cutoff class and
statement}\label{b.1.-geometry-cutoff-class-and-statement}

Use the definitions of Section 1. Write \(d_e=d_{ij}\),
\(E=(\sum_e d_e^2)^{1/2}\). Fix \(T<\infty\),
\(w\in C_c^\infty((0,\infty))\) supported in \([1,4]\), and a fixed
smooth \(f\) equal to zero on \([0,1]\) and one on \([2,\infty)\), with
\(0\le f\le1\). Put \[
 N_{\epsilon,\eta}=1-\prod_e f(d_e/(\epsilon\eta)).
\] For sufficiently small fixed \(\epsilon_0>0\) there is a constant
\(C_T\) such that, for \(0<\epsilon\le\epsilon_0\), \(0<\eta\le T\),
\(n\ge1\), and \(|r_e|\le1/4\), \[
 |A_{w(E/\eta)N_{\epsilon,\eta}}(n,r)|
 \le C_T\|w\|_{C^6}\,n^{-12}\epsilon(1+|\log\epsilon|)^2. \tag{B.1}
\] The same proof allows additional smooth distance cutoffs with
uniformly bounded derivatives in the local cells described below,
including bounded-seminorm endpoint shell weights. Fixed changes of the
annulus constants change only the constants. No claim is made for
arbitrary sharp cutoffs.

We can change the anchored vertex for a distance-only integrand. In the
hyperboloid model write \(B_p\) for the canonical boost taking \(o\) to
\(p\). For a new anchor \(X_s=p\), replace all points by
\(B_p^{-1}X_i\). The old anchor becomes the point with spatial
coordinate the negative of that of \(p\). This map in the variable \(p\)
preserves hyperbolic volume, and for fixed \(p\) the remaining three
moving points undergo a common isometry. The inverse operation is the
opposite boost. Fubini and these two volume-preserving steps prove
equality of the anchored product integrals, whenever the absolute
integral on the localized support is finite. The bounds below also
establish this finiteness; alternatively perform the change first on
finite separated supports. Distance multipliers are unchanged.

In a bounded spatial hyperboloid chart \(X(x)=(\sqrt{1+|x|^2},x)\), \[
 d(x,y)=2\operatorname{arsinh}(\sqrt{Q(x,y)}/2),\qquad
 Q=|x-y|^2-(\sqrt{1+|x|^2}-\sqrt{1+|y|^2})^2.
\] On each fixed bounded chart the gradient norm of \(\sqrt{1+|x|^2}\)
is bounded by a number strictly less than one. Thus \(Q\asymp |x-y|^2\),
and volume density is smooth, bounded above and below. Writing the
difference of square roots as the integral of its gradient along the
segment gives \(Q=(x-y)^TG(x,y)(x-y)\), with smooth uniformly positive
\(G\). Consequently, off the diagonal, for every fixed integer
\(j\ge1\), \[
 |\partial^j d|\le C_{T,j}d^{1-j},\qquad
 |\partial^j(1/\sinh d)|\le C_{T,j}d^{-1-j}. \tag{B.2}
\] Indeed derivatives of \(Q\) are bounded by \(C_j |x-y|^{2-j}\), with
the negative powers interpreted on the bounded chart; the chain rule for
the square root and arsinh gives the first estimate and that for csch
gives the second. Squared distance is smooth across the diagonal. In
particular the derivatives of \(E/\eta\) in cells of widths at most a
fixed multiple of \(\eta\), on \(E\asymp\eta\), are bounded after
rescaling. All spatial charts and metric frames used below are related
by uniformly bounded invertible linear maps on the bounded physical set.

The mixed second derivative of a distance between distinct endpoints is,
in parallel orthonormal frames, \(-\operatorname{csch}(d)I\) on the two
common transverse directions, and zero in the radial directions. To see
this, differentiate \(\cosh d=-\langle X,Y\rangle_{1,3}\) in transverse
tangents (the first derivatives of \(d\) vanish there). A radial
variation along the geodesic has locally affine distance and its pairing
with a transverse variation vanishes. This gives rank two, kernel the
radial line, and nonzero singular values \(1/\sinh d\). In bounded
spatial charts those values are comparable to \(1/d\), with constants
depending on T. The rescaled formula extends to the Euclidean one as
distances shrink with fixed positive ratios, by the displayed formula
for Q. These facts establish the geometry required below without
importing a separate collision estimate.

\subsubsection{B.2. A column-scaled oscillatory
lemma}\label{b.2.-a-column-scaled-oscillatory-lemma}

For bounded boxes in \(\mathbb R^4_x\times\mathbb R^4_y\), let \(\Psi\)
be a real phase. Fix a positive diagonal matrix
\(\Lambda=\operatorname{diag}(\lambda_1,\lambda_1,\lambda_2,\lambda_2)\).
A common scale is the special case \(\lambda_1=\lambda_2\). Suppose the
matrix \(M=\Psi_{yx}\Lambda^{-1}\) stays in an operator-norm ball of
radius \(\mu/2\) around a fixed matrix \(M_0\) with least singular value
at least \(\mu>0\), on a convex enlarged box. Suppose also
\(\partial_y^\alpha\partial_x\Psi\,\Lambda^{-1}\) is uniformly bounded
for every multi-index with \(1\le |\alpha|\le7\). No bound is imposed on
pure-x terms of the phase, which disappear from the positive-order y
derivatives in the difference argument. Let the smooth compactly
supported amplitude have bounded y derivatives through order six. The
bounds may be imposed with other coordinates frozen as parameters. Then
the oscillatory integral over these eight coordinates satisfies \[
 |\int e^{i\Psi}h\,dx\,dy|\le C\|h\|_{C_y^6}(1+\lambda_1)^{-1}(1+\lambda_2)^{-1}. \tag{B.3}
\] Here and below a fixed common constant in the phase scales is
absorbed into C.

For proof, compare \(x,x'\) and set \(H=\Psi(x,y)-\Psi(x',y)\). The
fundamental theorem of calculus along the x segment gives
\(\nabla_y H=\bar M\Lambda(x-x')\), with \(\bar M\) in the same ball.
Thus \(|\nabla_y H|\ge(\mu/2)|\Lambda(x-x')|\); the higher y derivatives
of H are bounded by constants times that same norm. For
\(D=\lambda_1|x_1-x'_1|+\lambda_2|x_2-x'_2|\ge1\), integrate six times
by parts using \(\nabla_yH\cdot\nabla_y/(i|\nabla_yH|^2)\). Its
coefficients and required derivatives have size \(O(D^{-1})\), so the
kernel of the squared operator is bounded by
\(C\|h\|_{C_y^6}^2(1+D)^{-6}\); for \(D<1\) use the absolute bound.
There are no boundary terms since the amplitude is extended by zero
inside the enlarged box. The inequality
\((1+s+t)^{-6}\le(1+s)^{-3}(1+t)^{-3}\) and the two-dimensional
integrals give Schur bounds \(C(1+\lambda_1)^{-2}(1+\lambda_2)^{-2}\).
Taking the square root and testing on bounded-box constant functions
proves (B.3). The unused coordinates are integrated on bounded boxes
after freezing. This proof requires a margin for the \emph{averaged}
matrix. Pointwise invertibility alone is insufficient (for example a
full rotation averaged over a period is zero).

\subsubsection{B.3. The local mixed
matrices}\label{b.3.-the-local-mixed-matrices}

Expand the ten sines into their 1024 sign modes off the diagonals. The
large phase is \(n\sum_e\sigma_e d_e\); bounded offsets are part of the
amplitude. Work on physical boxes centered at a point of the prescribed
distance support, of widths \(h_0\) times the indicated local scales,
with fixed sufficiently small \(h_0>0\). In the normalized coordinates,
(B.2) shows that mixed matrices divided by their column scales have
bounded derivatives and change by \(O(h_0)\) after extracting the common
factor \(h_0^2\). To be precise, each selected endpoint width is at most
a constant times every incident edge length. Every additional derivative
brings a factor bounded by width/distance. The normalized mixed first
derivative has the sizes indicated in the following cases, and all the
fixed-order derivatives used in (B.3) have the same upper sizes. Hence,
once a uniformly invertible center minor is found, \(h_0\) can be fixed
small enough for the entire enlarged rectangular box and for all frozen
parameters. Rotations and selected coordinate minors are fixed on each
box, not differentiated across boxes. Different boxes can use different
minors. The support extensions preserve distance comparisons by choosing
\(h_0\) small with a fixed margin.

\textbf{Two pairs.} Take two disjoint free pairs of lengths comparable
to \(a,b\), with every cross distance comparable to \(\eta\),
\(a\le\epsilon_*\eta\), \(b\le C\eta\). Put the first endpoints on one
side and the second endpoints on the other, take widths a and b on the
respective pairs and select the two transverse directions of each
diagonal edge at the center. In the matrix after dividing columns by
\(na,nb\) and removing the fixed \(h_0^2\), the diagonal blocks A,D have
bounded inverses, and the off-diagonal blocks satisfy \(U=O(a/\eta)\),
\(V=O(b/\eta)\). The sign of each edge has no effect on the diagonal
inverse norms. Choose \(\epsilon_*\) so that
\(\|D^{-1}VA^{-1}U\|\le1/2\). The block factorization with Schur
complement \(D-VA^{-1}U\) then gives a uniform inverse. By the small-box
argument this is also a margin for averaged matrices. Thus the gain is
\((1+na)^{-1}(1+nb)^{-1}\), even when either scale is below one. The
anchor edges may have different lengths from the cross edges; the only
additional condition on them is that each chosen width is bounded by a
fixed multiple of that incident distance. They do not enter the mixed
matrix.

\textbf{Four comparable internal points.} Consider the internal K4 in a
4+1 configuration with all six internal distances comparable to D. Some
2+2 split has mixed rank at least four for every sign assignment. In a
noncollinear configuration, take any split, writing its four rank-two
3-by-3 blocks as
\(\left(\begin{smallmatrix}A&B\\ C&D'\end{smallmatrix}\right)\). If the
total rank were at most three and the top row block had rank three, the
lower rows would be its linear combinations, giving \(C=LA,D'=LB\). The
ranks force equal kernels for each pair of corresponding blocks, so both
endpoints on the other side lie on the same geodesic through a given
endpoint. This makes all four points collinear. The same argument
applies if the bottom row block has rank three. If both row blocks have
rank two, their two constituent image planes coincide, which likewise
makes all four points collinear. This contradiction proves the rank
claim. In the collinear case, order the four points along their line and
use the first two versus last two. If a,b,c are consecutive positive
gaps, the two scalar determinant products of the transverse 2-by-2
matrix have different absolute values because \[
 \sinh(a+b)\sinh(b+c)-\sinh(a+b+c)\sinh b=\sinh a\sinh c>0.
\] The Euclidean version replaces sinh by its argument and is also
strict. The two transverse copies therefore give rank four. For bounded
physical diameter and fixed internal comparison ratios, translate one
internal point to the origin and rescale by D. The normalized
configurations with all pairwise separations bounded below form a
compact parameter set including the flat limit. The maximum of the
fourth singular values over the finitely many splits has a positive
minimum there. Return to the bounded anchor chart by uniformly
invertible frame changes. Select a four-by-four minor at the center and
use widths D, a common phase scale nD, and (B.3). The gain is
\((1+nD)^{-2}\).

\textbf{Internal triangle and a separated fourth point.} Denote the
shortest and longest triangle scales by a and l, so the two longer
triangle edges are comparable to l, and let the fourth point be at
distances comparable to D from all three, with \(l\ll D\). If \(a/l\) is
small, label the shortest endpoints x1,y1, the third triangle vertex x2
and the separated point y2. Use widths a,a,l,D on these four vertices
and column scales na,nl. The normalized diagonal transverse blocks again
have uniformly bounded inverses; the upper-right and lower-left blocks
are respectively \(O(a/l)\) and \(O(1)\). This is the same Schur
argument as for two pairs. The gain is \((1+na)^{-1}(1+nl)^{-1}\).

For the comparable triangle case \(a/l\ge c>0\), all three triangle
widths are l and the separated point has width D. Put a triangle vertex
p and the separated point on the x side, the other two triangle vertices
on the y side. All normalized columns have common scale nl. As
\(l/D\to0\) in the bounded physical domain, in common transverse frames
the mixed matrix converges (along subsequences) to \[
 \mathcal M=\begin{pmatrix} A&sB\\ C&tB\end{pmatrix},\quad s,t\in\{\pm1\},
\] where A,C are signed Euclidean transverse projectors divided by their
normalized lengths, and B has rank two with both nonzero singular values
bounded below. This follows from (B.2), since the difference of the two
normalized distant blocks is \(O(l/D)\), and from the flat extension of
the near blocks. The endpoint frames can be taken common in the near
cluster in the limit; the distant frames are common at their single
endpoint. They are uniformly invertible changes of the original scaled
coordinates. Normalizing l by the actual longest triangle length changes
only fixed factors.

The following direct margin argument avoids a qualitative classification
of angles. Choose p to be the common endpoint of a longest and a
shortest edge (such an endpoint always exists). In the normalized
triangle let the two lengths be \(1\) and \(z=a/l\), with the remaining
length \(b\in[z,1]\). For their unit directions \(u,v\), write
\(P_u=I-uu^T\) and \(P_v=I-vv^T\). After subtracting \((t/s)\) times the
first block row from the second, the lower-left block is, up to signs
and exchange of the two blocks, \[
 D_*=z^{-1}P_u\pm P_v.
\] If \(z\le3/4\), on \(u^\perp\) its norm on any vector is at least
\((z^{-1}-1)\) times the vector norm. By the singular-value min-max
principle, \(\sigma_2(D_*)\ge1/3\). If \(z\ge3/4\), the cosine law gives
\(z/2\le u\cdot v\le1/(2z)\le2/3\). On their two-dimensional span the
determinant has magnitude \(z^{-1}(1-(u\cdot v)^2)\ge5/9\), for either
choice of sign. The operator norm there is at most \(z^{-1}+1\le7/3\).
Both singular values on that span are therefore at least \(5/21\). In
particular in every case \[
 \sigma_2(D_*)\ge5/21. \tag{B.4}
\] This inequality includes the collinear small-z cases; collinearity is
impossible in the large-z case. It holds for signed projectors
regardless of the distant block B.

The row-reduced matrix has form
\(\left(\begin{smallmatrix}A&sB\\D_*&0\end{smallmatrix}\right)\). Select
two singular directions of B and two of D\_* with the indicated lower
bounds, and project each row block onto the corresponding two output
directions. The resulting 4-by-4 matrix is block triangular after a row
permutation, with diagonal inverses bounded by \(1/\sigma_2(B)\) and
\(21/5\); its off-diagonal norm is bounded by \(\|A\|\), which is
bounded because \(a/l\ge c\). Its inverse is uniformly bounded by the
triangular inverse formula. The row operation has bounded norm and
inverse. Hence the fourth singular value of \(\mathcal M\) has a
positive margin independent of the triangle angle and distant direction.
A sequence with \(l/D\to0\) violating this margin would have a limit of
the displayed form, a contradiction. Thus a fixed small l/D threshold
suffices. Select the corresponding four normalized directions, keep the
box small, and use (B.3) with the common scale nl. Since a is comparable
to l this gives the required \((1+na)^{-1}(1+nl)^{-1}\) gain. The
constants may depend on the fixed comparison lower bound c and T, not on
l/D or the labels.

\subsubsection{B.4. Hierarchical classification and volume
accounting}\label{b.4.-hierarchical-classification-and-volume-accounting}

Let \(s_1\le\cdots\le s_4\) be the ordered edge lengths of a Kruskal
spanning tree of the five points. Its maximum edge is comparable to the
diameter (a tree path contains at most four edges). At any cut in the
ordered tree, cross-component distances are at least the next merging
length; the internal diameter of a component is at most its tree path
length. On an outer shell of scale \(\eta\), choose fixed thresholds in
this order. First choose \(\tau_3\) small enough for the two-component
cut when \(s_3\le\tau_3s_4\). If that cut is not selected, cross
distances for the three-component cut have a fixed lower comparison
bound from \(\tau_3\). Now choose \(\tau_2\) sufficiently small for
\(s_2\le\tau_2s_4\). If neither cut applies, choose \(\tau_1\) after
fixing the comparison bound from \(\tau_2\); use the four-component cut
when \(s_1\le\tau_1s_4\). If no cut is selected, all distances have a
fixed positive ratio to \(\eta\). The selected clusters have small
diameters relative to their fixed comparable external separation. For
4+1, apply the same descending-threshold rule to the three edges of the
internal K4 tree, first selecting 2+2 or 3+1, then 2+1+1, otherwise the
comparable K4. The thresholds for the internal triangles are chosen by
first fixing the small a/l threshold and then the small l/D threshold in
B.3. All threshold decisions are fixed and have a finite factor of
slack; none depends on n, eta or epsilon. The global minimum is the
smallest tree-edge length. Thus for sufficiently small epsilon the near
cutoff belongs to one of the proper-cluster types, and a shortest edge
occurs inside a cluster.

Use a nonnegative smooth dyadic partition of unity on each positive edge
distance, with support in a fixed interval of ratios, and take the
product for all ten edges. Each positive-distance configuration lies in
boundedly many such assignments. For an assignment that intersects the
near-cutoff shell choose one representative in that intersection, and
use its tree classification, vertex labels and shortest pair. Every edge
length on that assignment\textquotesingle s support is within a fixed
factor of its representative length. Choose the preceding thresholds
with this factor and the small-cell extensions in mind. Thus the
comparison and smallness conditions continue to hold throughout the
support of that assignment, even if its actual tree changes. No
nonsmooth tree decision is differentiated. For fixed labels and a tuple
of scales in the table below, there are only boundedly many ten-edge
assignments: every edge belongs to one indicated scale up to a fixed
factor, which permits only finitely many dyadic indices. This eliminates
an extra counting factor.

For each assignment the widths in B.3, including the far endpoint width
D in the internal triangle, are no greater than a fixed multiple of the
shortest incident edge. Product-grid cells can therefore be enlarged by
a small fixed fraction of the widths without violating any edge
comparison. A smooth grid partition (with bounded multiplicity) has
uniformly bounded normalized derivatives. The product of the cell
volumes, summed over the cells meeting the support, is bounded by the
volume of the same type with comparisons enlarged by a fixed factor:
take the disjoint base boxes of that product grid; each lies in the
enlarged constraints. Rotating or extending the boxes to apply B.3
changes volumes by only fixed factors. There is no factor counting short
cells in a much larger region after this volume bound has been used. The
derivative bound for the amplitude on each box is its
reciprocal-distance envelope times \(C_T\|w\|_{C^6}\) by (B.2). On the
transition of an edge cutoff at \(\epsilon\eta\) the incident width is
bounded by that distance, so derivatives of the near multiplier have the
same uniform bound. Radial shell and endpoint cutoffs have bounded
rescaled derivatives on their transitions. The offsets
\(e^{i\sum_e\sigma_e r_e d_e}\) and volume densities preserve these
bounds for fixed T.

Choose the anchor and pair assignments as follows: for a single pair use
another pair of singleton vertices and the remaining singleton as
anchor; for two pairs use the singleton as anchor; for a triangle choose
its third vertex as anchor, and the other two vertices (a pair or two
singletons) as the second pair. For 4+1 use the external singleton as
anchor. Changing anchor is allowed by B.1. The volume bound in each row
is obtained by integrating successive vertices along a spanning tree:
each tree edge of length at most a constant times s costs at most
\(C_T s^3\) in volume. The inverse-distance product gives one inverse
power for each of the ten edges. In the table each internal triangle has
short scale a and longer scale l; D is the internal K4 diameter. The
scales a,b,l,D are bounded above by fixed multiples of eta. In the first
and third rows the long pair is at scale eta, not a new internal scale.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2000}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Cluster pattern
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Volume bound
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Inverse-distance product
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Oscillatory scales
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Bound after oscillation (omit \(C_T n^{-12}\))
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
2+1+1+1 & \(\eta^9a^3\) & \(\eta^{-9}a^{-1}\) & a, eta & \(a/\eta\) \\
2+2+1 & \(\eta^6a^3b^3\) & \(\eta^{-8}a^{-1}b^{-1}\) & a,b &
\(ab/\eta^2\) \\
3+1+1 & \(\eta^6a^3l^3\) & \(\eta^{-7}a^{-1}l^{-2}\) & a,eta &
\(al/\eta^2\) \\
3+2 & \(\eta^3a^3l^3b^3\) & \(\eta^{-6}a^{-1}l^{-2}b^{-1}\) & a,b &
\(alb/\eta^3\) \\
4+1, comparable K4 & \(\eta^3D^9\) & \(\eta^{-4}D^{-6}\) & D,D &
\(D/\eta\) \\
4+1, internal 2+1+1 & \(\eta^3a^3D^6\) & \(\eta^{-4}a^{-1}D^{-5}\) & a,D
& \(a/\eta\) \\
4+1, internal 2+2 & \(\eta^3a^3b^3D^3\) &
\(\eta^{-4}a^{-1}b^{-1}D^{-4}\) & a,b & \(ab/(D\eta)\) \\
4+1, internal 3+1 & \(\eta^3a^3l^3D^3\) &
\(\eta^{-4}a^{-1}l^{-2}D^{-3}\) & a,l & \(a/\eta\) \\
\end{longtable}

Indeed, the factor from the ten label denominators is \(O(n^{-10})\),
and for any positive s, \((1+ns)^{-1}\le(ns)^{-1}\); this last,
deliberately weaker inequality works even at sub-wavelength distances.
The bounds hold for every sign mode. Prior to taking the oscillatory
gains the volume times inverse-distance product is summable over
internal dyadic scales (including nested 2+2 where \(a,b\le CD\)); for
example the last row is proportional to \(a^2 l/\eta\), and the
preceding row to \(a^2b^2/(D\eta)\). The comparable row has no internal
singular subscale. Thus finite separated dyadic sums pass to the
original near integral by absolute domination for fixed n and eta. The
collision set itself has measure zero, and the original normalized sine
kernel is continuous there. This argument does not need the global
absolute-integrability theorem to prove (B.1).

\subsubsection{B.5. The minimum-edge
sum}\label{b.5.-the-minimum-edge-sum}

Normalize scales by eta and absorb fixed-factor differences by finitely
many index shifts. Write \(\epsilon\asymp2^{-k}\). In the first four
rows a near cutoff puts at least one shortest internal scale below a
constant times epsilon; summing the positive powers in the last column
gives \(O(\epsilon)\). In the comparable K4 row D is likewise below a
constant times epsilon. For the remaining three rows, write
\(D=2^{-i}\), \(l=2^{-j}\), \(a=2^{-h}\) as appropriate. The necessary
sums for the internal 2+1+1 and 3+1 cases are respectively \[
 \sum_{i\ge0}\sum_{h\ge\max(i,k)}2^{-h}=(k+2)2^{1-k},\qquad
 \sum_{h\ge k}\binom{h+2}{2}2^{-h}=(k^2+5k+8)2^{-k}.
\] For internal 2+2 use the union of the two constraints a or b small,
and sum \(\sum_{b\le D}b=2D\) (or exchange a,b), obtaining at most four
times the first sum. Both displayed identities follow from the first two
moments of the geometric series. Combining the eight rows proves (B.1).
The logarithms in this proof arise from the number of allowed larger
internal dyadic scales, and have not been removed. \(\square\)

\textbf{Audit boundary.} This rederivation puts the finite-radius
estimate into the manuscript, including the local average margin, the
explicit limiting triangle margin (B.4), support extension,
disjoint-base-box volume accounting, and scale sums. It does not prove
C, certify the distinct-critical-rank classification of Section 3 or
compute the reciprocal-power exponents of Section 4. It is not a proof
for a family whose physical diameter grows without bound. No external
referee has reviewed this argument.

\subsection{Appendix C. Global exterior estimates (internal
rederivation)}\label{appendix-c.-global-exterior-estimates-internal-rederivation}

This appendix supplies estimate C for the exact smooth cutoff families
in Sections 2 and 5. It uses the local integral lemma and
bounded-cluster geometry proved in Appendix B, but does not apply a
bounded-radius constant to a growing radius. The two additional
ingredients are a distance-tree counting estimate and uniform local
estimates at infinity. All constants below may depend on fixed cutoff
functions and fixed thresholds, never on the tail radius, n or the
bounded offsets. This is an internal analytical rederivation, not an
independent referee report. All integrals use the fixed volume
convention in Section 1. Harmless factors of \(\kappa^4\) are absorbed
into constants.

\subsubsection{C.1. A distance tree, net counting, and absolute
domination}\label{c.1.-a-distance-tree-net-counting-and-absolute-domination}

Use the fixed anchor o. For the four moving points let \(r_i=d(o,X_i)\)
and \(t_{ij}=(r_i+r_j-d_{ij})/2\). At a common time \(s\le t_{ij}\) the
two rays from o to these points have distance less than one. In fact,
with angle \(\theta\) at o, the hyperbolic cosine rule gives \[
 \sinh^2(d_{ij}/2)=\sinh^2((r_i-r_j)/2)+\sinh r_i\sinh r_j\sin^2(\theta/2),
\] and the two points at time s have half-distance sinh equal to
\(\sinh s\sin(\theta/2)\). Since \(\sinh s/\sinh r_i\le e^{s-r_i}\), the
latter quantity is at most \(e^{-d_{ij}/2}\sinh(d_{ij}/2)\le1/2\). The
zero-radius case has s=0. The distance is therefore at most
\(2\operatorname{arsinh}(1/2)<1\).

Take the max-min path closure
\(t^*_{ij}=\max_{i\leadsto j}\min_{e\text{ on path}}t_e\) on the four
labels. A maximizing simple path has at most three edges. At time
\(t^*_{ij}\) its consecutive ray points are at distance less than one,
so \(t_{ij}\le t^*_{ij}\le t_{ij}+3/2\). The inequality
\(t^*_{ik}\ge\min(t^*_{ij},t^*_{jk})\) follows by concatenating paths.
Glue the four radial intervals by this equivalence at each depth. This
constructs a rooted tree with four labelled terminal vertices and root
label 5. Suppress unlabelled vertices with one child, allowing terminal
zero-length edges for labels coincident with a branch point. There are
at most seven edges. The resulting distances differ from the hyperbolic
distances by at most three. Rounding all depths down to integers
produces nonnegative integer lengths \(\ell_j\), with tree distances
\(D_{ij}\) satisfying \[
 |D_{ij}-d_{ij}|\le5,\qquad \sum_{i<j}D_{ij}=\sum_j k_j(5-k_j)\ell_j. \tag{C.1}
\] Here \(k_j\) is the number of the five labels on the side of the edge
away from the root, so \(1\le k_j\le4\). The second identity counts each
traversal of an edge by a pair of labels. On any simple path between
labels at most two edges have singleton cuts (k=1 or 4); they can occur
only at its two terminal labels. These statements include the
zero-length edges.

Take a maximal separated net of any fixed mesh \(0<h\le1\), containing
o. It is countable, covers the space by radius-h balls, and the number
of its points in a ball of radius R is at most \(C_h e^{2R}\), by
disjoint balls of radius h/2 and the volume formula
\(4\pi\int_0^R\sinh^2 t\,dt\). Smooth normalized radial bumps equal to
one on radius h and supported in radius 2h give a partition with
uniformly bounded local derivatives, since the overlap is bounded. For a
tuple of net centers use the preceding tree. Realize each internal tree
node by a nearest net point to a representative descendant ray at the
rounded node depth. The ray comparison along at most three edges shows
that its distance from the parent representative is at most
\(\ell_j+6\). Labels are the original net centers; repetitions are
allowed. For fixed tree topology and integer lengths, enumerate child
centers from their parent. This counts at most \(C_h e^{2\sum\ell_j}\)
leaf tuples. The topologies form a finite set. A repeated center for the
members of a cluster is allowed: the cluster-center tuple is recovered
from the repeated labelled tuple, so the same upper count applies.

For absolute integrability, on radius-one net cells use
\(g(d)=\max(1,d^{-1})\), with \(1/\sinh d\le3e^{-d}g(d)\). The product
of the ten g factors is integrable on the product of cells with a bound
independent of their centers. Indeed, apply Hölder to the 125 spanning
trees of K5, using that each of the ten edges occurs in 50 trees. The
integrand is the geometric mean of tree products
\(\prod_{e\text{ in tree}}g(d_e)^{5/2}\). Each such tree product has
uniformly bounded integral: integrate leaves in turn, using the uniform
volume bound on a cell and the finiteness of
\(4\pi\int_0^1 r^{-5/2}\sinh^2r\,dr\). The anchor is the last vertex.
Thus after the net count the absolute weight of a length tuple, up to a
fixed constant, is at most \(\prod_j e^{-c_j\ell_j}\) with
\(c_j=k_j(5-k_j)-2\in\{2,4\}\). A polynomial distance factor of fixed
degree m costs at most \(C_m(1+\sum\ell_j)^m\). Summing proves absolute
integrability, even with that factor. In particular sine expansions,
anchor changes of distance-only weights, and limits of finite cell and
dyadic sums can use absolute domination for each fixed n.

We shall also use the following counting variant. A local estimate can
multiply the original exponential envelope by \(e^{pD_{uv}}\) for a
single path, or by \(e^{p(D_{pq}+D_{uv})}\) for two edge-disjoint paths,
with \(0\le p\le3/2\). The modified coefficients are
\(c_j-p\mathbf1_{j\text{ on selected paths}}\ge1/2\). For \(p=1\) they
are at least one. Given diameter at least T (with a bounded allowance
for the cell diameter and the error in C.1), some labelled path has
length \(q\ge T-O(1)\). Its edges with the smallest permitted
coefficient \(c_{\min}=2-p\) number at most two: they must have
singleton cuts. Sum all off-path lengths geometrically, and then sum the
lengths of path edges whose coefficients exceed \(c_{\min}\), keeping
the total path length q fixed. The remaining at most two lengths can be
assigned in at most \(1+q\) ways. The excess coefficients in each
application below are at least 1/2. Thus the total is bounded by \[
 C(1+T)e^{-(2-p)T}. \tag{C.2}
\] If there are fewer than two minimal edges, the same upper bound
applies. The m-weighted absolute envelope has the corresponding bound
\(C_m(1+T)^{m+1}e^{-2T}\). This proves the uniform tree summation used
below, not just a finite set of example trees.

\subsubsection{C.2. Endpoint-local coordinates and anisotropic integral
estimates}\label{c.2.-endpoint-local-coordinates-and-anisotropic-integral-estimates}

For fixed positive separation b, use local orthonormal charts at two
centers at distance r\(\ge b/2\). Put \(F(v)=\sqrt{1+|v|^2}\),
\(p_\pm=F(v)\pm v_1\), \(q_\pm=F(w)\pm w_1\), and \(t=e^{-r}\), with the
second frame obtained by the boost along the joining geodesic. Then \[
 H=t\cosh d=\tfrac12(p_-q_++t^2p_+q_-)-t v_\perp\cdot w_\perp,
 \quad d-r=\log(H+\sqrt{H^2-t^2}),\quad e^r\operatorname{csch}d=(H^2-t^2)^{-1/2}. \tag{C.3}
\] These identities follow by multiplying the Lorentz boost matrix.
Choose the chart radius small relative to b. For r\(\ge2\) the square
root denominator is uniformly positive: the chart changes the distance
by a fixed bounded amount less than 1/4, and \(t\sinh d\) is bounded
below. All fixed-order derivatives are uniformly bounded on this
compactified parameter set, including t=0. At t=0 the expression for d-r
is \(\log p_-+\log q_+\). All derivatives involving both endpoints
therefore vanish there and are O(t), by the mean value theorem in t. For
b/2\(\le r\le2\) use the finite compact interval with positive
separation. Rotating either frame changes these derivative bounds by
fixed factors. Consequently all mixed positive-order derivatives of d
are \(O_b(e^{-r})\), all positive-order single-endpoint derivatives are
\(O_b(1)\), and the csch amplitude and its derivatives are
\(O_b(e^{-r})\). At the centers the transverse mixed block of d is
\(-\operatorname{csch}r\, I_2\) in parallel frames (Appendix B.1). Its
e\^{}r-normalized two nonzero singular values are \(2/(1-e^{-2r})\),
bounded below by two. Normalized derivatives give small variation on a
sufficiently small local box. For edges inside a small cluster use (B.2)
in a bounded isometric chart. All these assertions are independent of
the absolute position of the centers.

We use (B.3) for two groups of two selected coordinates with column
scales \(\lambda_1,\lambda_2\). It is enough that the average of the
normalized mixed matrices along each x segment have a uniform inverse
norm and that the normalized higher mixed derivatives be bounded; the
proof of B.2 uses exactly these facts. A convenient sufficient condition
for the 2-by-2 block case is that the diagonal blocks have uniformly
bounded inverses, vary by a sufficiently small amount on the enlarged
box, the off-diagonal blocks have bounded norms, and their product of
norm bounds times the two inverse bounds is at most 1/2. The same is
then true for the average, by the block inverse formula. Alternatively,
for a fixed minor whose normalized inverse is bounded, make the box
sufficiently small to remain within half its singular-value margin. In
each case we use smooth partitions supported inside enlarged convex
boxes. They are constructed by fixed-shape product grids after
isometries into bounded charts. Distinct coordinate choices and
rotations are fixed per box. For each prescribed set of relative widths,
the sum of their volumes is bounded by the enlarged geometric volume
constraints, as in B.4. Extra subdivisions by a factor \(w\ge1\) in
three coordinates cost at most \(O(w^3)\) cells but multiply each volume
by \(w^{-3}\). Bounded overlap and smooth normalized derivatives are
preserved by the rescaling. These arguments allow countably many center
cells because the absolute integral has already been established in C.1.

\subsubsection{C.3. Fixed positive separation: the separated-quartet
part}\label{c.3.-fixed-positive-separation-the-separated-quartet-part}

Fix b\textgreater0 and restrict to all distances at least b. Use the
smooth distance weights defined below. There are 15 choices of two
disjoint edges among five labels. A choice \(pq,uv\) is called separated
if both alternative pairing sums exceed \(d_{pq}+d_{uv}\) by at least a
fixed K. Use smooth switches that vanish for gap at most K and equal one
for gap at least K+1, multiplying the two switches. In a fixed order,
take each product times the complements of the preceding products; the
remaining product is the residual star weight. All these distance-only
weights have bounded endpoint derivatives on the separated domain by
C.2. Choose the unused label as anchor before using net cells, as
justified by B.1 and C.1.

In a center tuple write
\(a=d^c_{pq}, b'=d^c_{uv}, c=d^c_{qu}, d'=d^c_{pv}\). Use sufficiently
fine fixed nets so that center distances are at least b/2 and errors in
each pairing gap are at most 16. The two pair orientations may be chosen
for each fixed tuple. For either orientation \(U_0=b'-c,V_0=a-d'\)
satisfy \(U_0+V_0\le-K+16\). Put \(w=e^{\max(0,U_0,V_0)}\); at most one
exponent is positive. Choose \(t_1t_2=w^{-1}\) by shrinking t1 if U0 is
positive and t2 if V0 is positive (the other is one). With x=(p,u),
y=(q,v), widths h,h on x and \(ht_1,ht_2\) on y, select two transverse
coordinates per endpoint. Extract the column scales
\(\lambda_1=nt_1e^{-a},\lambda_2=nt_2e^{-b'}\), ignoring the fixed
factor h squared. The diagonal inverse bounds follow from C.2.
Off-diagonal norms are bounded by \(C_b(t_1/t_2)e^{U_0}\) and
\(C_b(t_2/t_1)e^{V_0}\), respectively, hence bounded, and their product
is \(O_b(e^{-K+16})\). Higher normalized mixed derivatives obey the same
estimates because each added width is bounded. First choose K
sufficiently large for the Schur margin of C.2, then h sufficiently
small for the diagonal variation. The oscillatory gain is
\((1+nt_1e^{-a})^{-1}(1+nt_2e^{-b'})^{-1}\). All normalized amplitude
derivatives are bounded after factoring out \(n^{-10}e^{-\sum d^c}\), by
C.2 and the fixed smooth weights. The unused coordinates have bounded
ranges in normalized boxes. The finer-cell volume cancellation explained
in C.2 now yields, on the tuple, a bound \[
 C_b n^{-12}\exp(-\textstyle\sum d^c+a+b') w. \tag{C.4}
\] This does not require either oscillation scale to exceed one, since
\((1+s)^{-1}\le s^{-1}\) for every positive s.

Apply the integer tree C.1 to the center tuple. For four marked vertices
in a tree, the smallest pairing sum is strictly smaller than both others
exactly when its two paths are edge-disjoint with a positive connector
length; the gap is twice the connector length. This follows by reducing
their four-terminal subtree to its branches and central segment. Since
K-16\textgreater20, the selected pairing has this strict property in the
approximate tree (the error of a pairing-gap comparison is at most 20).
Let A,B be the two path lengths and H the connector. Orient each pair so
that q and v are the nearer endpoints to the connector, at distances
x\(\le A/2\), y\(\le B/2\). The two cross distances are \(x+H+B-y\) and
\(A-x+H+y\). Therefore \(\log w\le\max(0,|x-y|-H)+10\le(A+B)/2+10\), and
\(a+b'\le A+B+10\). The penalty in (C.4) is at most \(3(A+B)/2+20\).
Formula (C.2), with the disjoint paths and p=3/2, proves the tail bound
\(C_b n^{-12}(1+T)e^{-T/2}\). The choices of orientations were made only
within fixed net cells and are not differentiated. Summing the finite
smooth pairing weights proves the separated-quartet part.

\subsubsection{C.4. Fixed positive separation: the residual star and its
boundary
matrices}\label{c.4.-fixed-positive-separation-the-residual-star-and-its-boundary-matrices}

On the residual weight, no quartet has both gaps at least K+1. Apply the
approximate tree to the actual points. Any internal edge with a 2+3 cut
of length L gives a quartet choosing two labels on each side, whose two
alternative sums exceed its own by at least 2L in the tree. Hence L is
at most (K+21)/2. Contract all these internal edges, whose total length
is bounded by \(7(K+21)/2\). The resulting star gives nonnegative arms
\(l_i\) and \[
 |d_{ij}-l_i-l_j|\le B_0:=5+7(K+21)/2. \tag{C.5}
\] No realization of arbitrary abstract tree data in hyperbolic space is
asserted.

We need uniform mixed rank four for four free vertices in a
configuration where some of them go to infinity with separated
directions, and the others stay in a fixed bounded set. Four finite
vertices are treated by B.3. The remaining needed models are four ideal
vertices, one ideal and three finite, and two ideal and two finite. Here
an ideal vertex means the boundary direction at a chosen center, with
its radial length held as a parameter. We give the algebra and a new
quantitative bound for the four-ideal case.

At a center, for polar coordinates \((R_i,\omega_i)\), set
\(u_i=e^{-R_i}\) and \(\xi=\omega_i\cdot\omega_j\). The distance formula
is \[
 4H_{ij}=(1-\xi)(1+u_i^2u_j^2)+(1+\xi)(u_i^2+u_j^2),\quad H_{ij}=e^{-R_i-R_j}\cosh d_{ij}.
\] If the center Gromov products are at most B, \(H_{ij}\ge e^{-2B}/2\).
For two sufficiently long vertices their angular directions are
uniformly separated. The normalized distance \(d_{ij}-R_i-R_j\)
converges in every fixed angular derivative to \(\log((1-\xi)/2)\) as
both lengths go to infinity; this follows directly from
\(\log(H_{ij}+\sqrt{H_{ij}^2-u_i^2u_j^2})\). The same formula gives
uniformly bounded derivatives of
\(e^{R_i+R_j}\operatorname{csch}d_{ij}\). For one bounded vertex
\(Y=(Y_0,Y_{\rm sp})\) and one long vertex, put
\(H_0=Y_0-\omega\cdot Y_{\rm sp}\), \(H_1=Y_0+\omega\cdot Y_{\rm sp}\).
Then \(d-R=\log((H_0+u^2H_1+\sqrt{(H_0+u^2H_1)^2-4u^2})/2)\). On a fixed
bounded finite set \(H_0\) has a positive lower bound. This gives
convergence, with all fixed derivatives, to the Busemann function
\(\log H_0\); \(e^R\operatorname{csch}d\) has bounded derivatives as
well. Finite-finite derivatives are uniform on the fixed bounded set
with separation b.

\textbf{Four ideal points.} Use a common stereographic chart with
\(|z_i|\le R_z\) and \(|z_i-z_j|\ge s_z>0\); a finite family of such
charts suffices by compactness of the separated direction space. Up to
one-variable summands, the ideal edge phase is \(\log|z_i-z_j|^2\). Its
mixed real bilinear form is
\(2\operatorname{Re}(\sigma_{ij}\delta z_i\delta z_j/(z_i-z_j)^2)\). For
each 2+2 partition let B\_z be the corresponding complex 2-by-2 matrix
of these signed inverse squares (without the factor two). Put
\(A=(z_1-z_2)(z_3-z_4), B=(z_1-z_3)(z_2-z_4), C=(z_1-z_4)(z_2-z_3)\);
B=A+C. Relabel or change the sign of one product to write this as y=1+x
after division by a product of maximal modulus L. Then \(|x|,|y|\le1\).
For arbitrary signs \(e,f\in\{-1,1\}\), it is impossible that both
\(|x^2-e|<1/4\) and \(|y^2-f|<1/4\). Indeed if the first inequality
holds, one root a of e (one of 1,-1,i,-i) satisfies \(|x-a|<1/4\): the
product of the two root distances is less than 1/4 and their maximum is
at least one. The roots 1, i, -i contradict \(|y|\le1\), since
\(|1+a|-1/4>1\). The root -1 gives \(|y|<1/4\), contradicting the second
inequality. Thus at least one comparison of squared products has
difference at least \(L^2/4\), for the signs of the corresponding two
determinant terms. Each comparison occurs in one of the three
partitions. Since each denominator product has modulus at most L, at
least one partition has \[
 |\det B_z|\ge (4L^2)^{-1}\ge (64R_z^4)^{-1},\qquad
 \sigma_{\min}(H^{\rm real}_{yx})\ge s_z^2/(64R_z^4). \tag{C.6}
\] For the second estimate, \(\|B_z\|\le2s_z^{-2}\), the product of its
two singular values is the determinant modulus, and the real bilinear
form has singular values twice those of the complex matrix, each
repeated twice. This last fact follows by representing multiplication by
a complex matrix in real coordinates and composing with complex
conjugation, an orthogonal map. Estimate (C.6) is a bound for the
\emph{limiting} angular matrix in this chart; it is not a numerical
lower bound for the physical mixed matrix at an arbitrary radius.

\textbf{One ideal, three finite points.} The finite-ideal mixed matrix
has rank two, with finite-side image the covectors annihilating the
geodesic tangent toward the ideal point. To see this, move the finite
point to the origin by an isometry; the boundary changes by a
nonsingular conformal chart change, and the Busemann function changes by
an additive function of the boundary alone. At the origin its spatial
gradient is -\(\omega\), whose angular derivative has rank two. If the
finite triple is noncollinear, use two finite row vertices versus one
finite and one ideal column vertex. Each of the four blocks has rank
two. If total rank were at most three and one row block had rank three,
the other rows would be its linear combinations, forcing the two
finite-finite column blocks to have identical kernels. Their kernels at
the common finite column point are distinct geodesic directions, a
contradiction. If both row blocks have rank two, their two image planes
coincide at each finite row vertex, so both row vertices are on the
geodesic from the finite column vertex toward the ideal point, again a
contradiction. Thus rank is at least four.

For a collinear triple take the finite column vertex at an endpoint of
the line, at coordinate \(s_y\); row coordinates \(s_1,s_2>s_y\) are
distinct. In parallel frames the finite-finite stack is transverse, with
coefficients of magnitude \(1/\sinh(s_i-s_y)\). Put
\(H(s)=\cosh s-\cos\theta\sinh s\), where the ideal direction lies in
the plane of the line and has polar angle \(\theta\). The longitudinal
component of the mixed Busemann derivative in the polar direction is
\(\sin\theta/H(s)^2\); the azimuthal transverse component is -\(1/H(s)\)
times the azimuthal tangent displacement. These are obtained by
differentiating \(\log H(s)\) and the hyperboloid expression in a
transverse coordinate. For 0\textless{}\(\theta\)\textless{}\(\pi\),
intersection of the ideal column image with the finite stack requires
vanishing polar displacement. At the poles both directions are
transverse with the same coefficient magnitude \(1/H(s)\). In either
case a nonzero intersection requires equality of the absolute ratios
\(\sinh(s_i-s_y)/H(s_i)\) at i=1,2. But the derivative of this function
is \(H(s_y)/H(s)^2>0\). Thus the two rank-two images are disjoint and
total rank is at least four, with any signs.

\textbf{Two ideal, two finite points.} Send the ideal points to 0 and
infinity in the upper-half-space model. Finite coordinates are (X,t),
t\textgreater0. The mixed finite-ideal matrices, after removing the
common -2 factor, in boundary coordinates at 0 and inverted coordinates
at infinity are \[
 E_\infty=\binom{I_2}{0},\qquad E_0=\binom{I_2/D-2XX^T/D^2}{-2t X^T/D^2},\quad D=|X|^2+t^2.
\] Indeed the two Busemann functions in these boundary charts are
\(\log((|X-p|^2+t^2)/t)\) and \(\log((1-2X\cdot q+D|q|^2)/t)\),
evaluated at p=q=0 after differentiating. The ideal-ideal block there is
-2I in the same coordinates. First use the two finite points as rows and
the two ideal points as columns. A nonzero kernel requires
\(X_i\cdot v_0=0\) and \(\sigma_{i\infty}v_\infty+\sigma_{i0}v_0/D_i=0\)
for i=1,2. Hence the only possible rank failure is D1=D2 with the X\_i
collinear. Both X\_i cannot be zero since the finite points are
distinct. They lie on the same semicircular geodesic in the vertical
plane through the two ideal vertices, of radius \(\sqrt D\), with
endpoints distinct from 0 and infinity. Use instead rows=(infinity,
finite 1) and columns=(0, finite 2). Eliminate the invertible
ideal-ideal block. In the plane, reflection symmetry decouples in-plane
and out-of-plane variables; the 2-by-2 in-plane Schur complement is a
difference of two nonzero rank-one matrices. The finite-finite one has
image and row lines annihilating the tangent of the semicircle; the
product through the ideal-ideal block has image and row lines
annihilating the respective tangents toward 0 and infinity. The two
image lines are different, as are the two row lines, since these
geodesics have distinct ideal endpoints. In these two-dimensional input
and output planes, write the Schur complement as
\(\alpha u_1v_1^T+\beta u_2v_2^T=[u_1,u_2]\operatorname{diag}(\alpha,\beta)[v_1,v_2]^T\).
The two column vectors are independent, the two row vectors are
independent, and \(\alpha\beta\ne0\). Its determinant is therefore
\(\alpha\beta\det[u_1,u_2]\det[v_1,v_2]\ne0\), regardless of the signed
coefficients. Thus the Schur complement has rank at least two, and the
full mixed rank is at least four. The signs do not affect the argument.

These models supply a uniform margin on every compact family with
bounded finite radii, separated finite points and separated ideal
directions. Use all three partitions and all possible four-by-four
minors, then take the minimum of their maximum modulus on the compact
family; it is strictly positive by the rank proofs. Derivatives and the
perturbation to sufficiently large finite radii are uniform by the
distance formulas above. Choosing a fixed small box around each
representative preserves the averaged minor margin, so (B.3) gives
n\^{}\{-2\}. The quantitative bound (C.6) provides a direct margin in
the four-ideal model. Neither pointwise rank alone nor a choice of
threshold circularly depending on itself is being used.

\subsubsection{C.5. Smooth star localization and radial/center
summation}\label{c.5.-smooth-star-localization-and-radialcenter-summation}

We detail the uniform localization needed for C.4. For each label choose
two other distinct labels and let \(L_i=(d_{ij}+d_{ik}-d_{jk})/2\). By
C.5, \(|L_i-l_i|\le3B_0/2\). When the diameter is large, choose a label
q with maximal arm and another p. On the geodesic p to q take the point
c0 at distance l\_p from p; it exists when \(l_q>B_0\). For another
label k the Gromov product of q,k at p differs from l\_p by at most
3B0/2. The ray comparison of C.1, applied up to the lesser of that
product and l\_p, shows \(|d(c_0,X_k)-l_k|\le4B_0+1\). The same bound
holds at p,q directly. Move c0 to a unit net center c, then all center
Gromov products are at most \(5B_0+3\). Choose a fixed B larger than
this by at least two. Smooth center cutoffs can be made using
\(\widehat R_i=\sqrt{1+d(c,X_i)^2}\) and
\(\widehat t_{ij}=(\widehat R_i+\widehat R_j-d_{ij})/2\); these differ
from their unsmoothed versions by at most one. Use the product of
switches equal to one for \(\widehat t_{ij}\le B-1\) and zero for
\(\widehat t_{ij}\ge B\). Thus some center product is one, and every
nonzero one has \(t_{ij}\le B\). Denote these products g\_c and
normalize by their sum where it is at least one, with a smooth bounded
extension of the reciprocal below one.

The center overlap is uniformly finite: any candidate c has
\(R_1=(d_{12}+d_{13}-d_{23})/2+t_{12}+t_{13}-t_{23}\), and analogously
R2. For two candidates these radii differ by at most 3B. The point at
parameter \(s=(R_1+d_{12}-R_2)/2\) on the ray from vertex 1 to 2 is at
distance at most \(t_{12}+1\le B+1\) from c, again by C.1. Two such
candidates are at distance at most 5B+2, so packing bounds their number.
The same holds on closures of supports. On a center support,
\(|R_i-L_i|\le2B\). Derivatives of the center partition are uniform in
the local coordinates of C.4: another center contributing a derivative
is within a fixed distance of c. For a finite vertex its \(\widehat R\)
relative to such a center is smooth on a fixed compact set. For a long
vertex the normalized distance to that center has the bounded-boost
formula of C.4, yielding uniform angular derivatives (if the vertex
radius is bounded use the smooth \(\widehat R\)). Bounded overlap then
controls derivatives of the normalized center weights. This avoids
differentiating the choice of a geometric witness center.

To separate short and long arms, choose numbers
\(L^{(0)}<\cdots<L^{(5)}\), successively. After fixing \(L^{(j)}\),
choose \(L^{(j+1)}\) so large that radii \(R_i\le L^{(j)}+1+2B\) for
short vertices and \(R_i\ge L^{(j+1)}-1-2B\) for long ones satisfy the
compact-family perturbation margin of C.4. This is possible by the
uniform convergence formulas. For sufficiently large diameter one L\_i
exceeds \(L^{(5)}\); then at least one of the five open bands contains
no L\_i. Thus the finite set of candidates (j, nonempty long-label set
J) with short L\_i at most \(L^{(j)}\), long L\_i at least
\(L^{(j+1)}\), covers the region with a unit margin of smooth switches.
Use switches equal to one on those inequalities, supported with slack
one, and the same ordered product-complement partition as in C.3. These
weights depend only on distances, so change anchor \emph{before}
introducing the center partition. For \textbar J\textbar=1,2,3 take a
long anchor, leaving respectively four finite, one ideal and three
finite, or two ideal and two finite free vertices. For
\textbar J\textbar=4 take the finite anchor, and for
\textbar J\textbar=5 any anchor, leaving four ideal free vertices. Thus
C.4 covers all possibilities without a separate three-ideal model.
Choose the center net in the new anchored coordinates. Anchor and radial
coordinates of long free points are fixed parameters for the local TT*
estimate. All finite points live in a bounded spatial chart; all ideal
directions live in finitely many bounded angular charts. Short vertices
are integrated in their full finite coordinates, with smooth cutoffs,
not sharp radius bins.

On the support, each long vertex contributes a factor \(e^{-R_i}\) to
each of its four incident inverse-sinh amplitudes, with all required
local derivatives bounded after extraction; this follows from C.4. The
TT* gain gives a fixed center and fixed long-radius integral bounded by
\(C n^{-12}e^{-4\sum_{i\in J}R_i}\), with finite point volumes absorbed
into C. A long anchor in a radius bin {[}k,k+1{]} gives at most
\(Ce^{2k}\) net centers. Each long free radius contributes at most
\(Ce^{2k}\) volume in such a bin. If the anchor is finite, the center
count is bounded. Thus the resulting weights are
\(C n^{-12}\prod_{i\in J}e^{-2k_i}\). Diameter at least T implies some
pair of radii has sum at least T, so either one or two long bins have
sum at least \(T-O(1)\), since the short radii are bounded. For two bins
the number of allocations with sum q is q+1; the other bins sum
geometrically. This gives \(C n^{-12}(1+T)e^{-2T}\). The fixed bounded
diameter part omitted at the beginning is handled by a fixed smooth
cutoff \(\chi(E/C_0)\), with a sufficiently large fixed \(C_0\), and the
four-finite rank proof (B.3) on all-separated compact support, giving
\(O(n^{-12})\); enlarge the constant for bounded T. All star
localizations were smooth. Combined with C.3 this proves \[
 |A_{\rm separated,\Delta\ge T}|\le C_b n^{-12}(1+T)e^{-T/2} \tag{C.7}
\] for the described smooth tail weights, with all distances at least b.
This includes bounded offsets, since they were treated as amplitudes
with uniform fixed-order derivatives after subtracting radial constants.
It is a bound on signed integrals, not on the integral of their absolute
values.

\subsubsection{C.6. Small clusters with arbitrary exterior
distances}\label{c.6.-small-clusters-with-arbitrary-exterior-distances}

Fix a positive exterior separation b first. There is a sufficiently
small fixed \(\delta_*(b)>0\) such that the following estimates hold
when each nontrivial cluster has diameter at most \(\delta_*(b)\), and
the distances between clusters are at least b. No comparison of
different exterior distances is imposed. Choose a fixed net mesh much
smaller than b and place a smooth net partition on the representative of
each cluster. After changing the anchor according to the pattern below,
the anchored cluster has representative at the origin. Interior points
are in a fixed bounded neighborhood of their representatives. Denote the
distance between representatives by \(d^c\), assigning the same
representative to all labels in a cluster. Exterior distances differ
from these by bounded amounts and their center distances are at least
b/2. Refine interior distances by a smooth dyadic partition, using the
bounded-cluster hierarchy of B.4. Each ten-edge dyadic assignment inside
a cluster is within a bounded number of indices of the lengths
prescribed below. As in B.4, grid widths are bounded by a fixed multiple
of the smallest incident interior scale (and by a fixed small constant
for exterior edges); every base box meeting the support lies in the
slightly enlarged geometric constraints. This proves the volume bounds
when summing the local estimates, including when the scales are
arbitrarily small.

The following are bounds per exterior net tuple, for each specified
interior scale tuple. The common factor is
\(n^{-12}\exp(-\sum_{i<j}d^c_{ij})\). We display the remaining interior
factors and additional exponential penalties explicitly. In a triangle a
is the shortest side and l the longer scale. For an interior K4, D is
its diameter. The letters a,b\textquotesingle{} denote two short pair
scales where relevant, with b\textquotesingle{} distinct from the fixed
exterior threshold b.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Pattern
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Interior volume times interior inverse distances, before oscillatory
gain
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Remaining factor after gain, with exponential penalty
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
4+1, comparable K4 & D³ & D \\
4+1, inner 2+1+1 & a²D & a \\
4+1, inner 2+2 & a²b\textquotesingle²/D & ab\textquotesingle/D \\
4+1, inner 3+1 & a²l & a \\
3+2 & a²l b\textquotesingle² & alb\textquotesingle{} \\
2+2+1 & a²b\textquotesingle² & ab\textquotesingle{} \\
3+1+1 & a²l & a exp(r) \\
2+1+1+1 & a² & a exp(3b\textquotesingle/2) (here b\textquotesingle{} is
an exterior center distance) \\
\end{longtable}

Here and below the gain supplies the two additional inverse powers of n
beyond the ten label denominators. We verify the gains, including
uniformity with exterior distances. For 4+1 choose the singleton as
anchor. The four free interior points are treated in the common bounded
chart of Appendix B. The four anchor edges do not enter the mixed
matrix; C.2 bounds their normalized amplitudes and derivatives by their
exponential envelopes. The four interior patterns of B.3 give respective
scales (D,D), (a,D), (a,b\textquotesingle), and (a,l). The interior
volume calculations of B.4 hold with the volume of the
representative\textquotesingle s net neighborhood in place of the
exterior ball volume. For instance the last interior pattern has volume
\(O(a^3l^3D^3)\) and inverse-distance factor \(O(a^{-1}l^{-2}D^{-3})\).
The displayed table follows. The diameter or smallest length hierarchy
within the K4 is exactly the finite-threshold hierarchy of B.4, so this
step uses its proved interior estimates on a \emph{fixed} bounded chart,
not a growing-diameter estimate.

For 3+2 choose the triangle vertex outside its shortest pair as anchor;
for 2+2+1 take the singleton. The four free points are two disjoint
short pairs of lengths a,b\textquotesingle. The pairwise transverse
blocks with local widths \(ha,hb'\) have bounded normalized inverses in
scales na,nb\textquotesingle. By C.2 the off-diagonal normalized bounds
are \(O_b(a)\) and \(O_b(b')\). Choose \(\delta_*(b)\) small enough that
their product has the Schur margin of C.2, and then h small for the
diagonal variation. The gain is \((1+na)^{-1}(1+nb')^{-1}\). The third
triangle vertex being anchored does not affect the mixed blocks. For 3+2
the interior volume times inverse distances is
\(a^3l^3b'^3/(al^2 b')=a^2l b'^2\), and for 2+2+1 it is
\(a^3b'^3/(ab')\). These give the next two rows.

For 3+1+1 take one of the singletons as anchor. Let the shortest
triangle pair have length a and the two longer sides length comparable
to l; let r be the center distance from the triangle to the remaining
singleton. First suppose a/l is smaller than a fixed threshold
\(\zeta(b)>0\) to be chosen. Put one endpoint p of the short pair and
the remaining singleton on the x side; put its partner and the third
triangle point on the y side. The widths are respectively a,1 and a,l
(times a common small h). Normalize the x columns by na and
\(nl e^{-r}\). The short and far diagonal blocks have bounded inverses
by B.1 and C.2. The upper-right off-diagonal block is \(O_b(a/l)\), the
lower-left \(O_b(1)\). This follows by multiplying the mixed derivative
size of the corresponding edge by the two endpoint widths before
dividing by the column scale. In particular the far mixed derivative is
\(O_b(e^{-r})\), even for arbitrary r. Choose \(\zeta(b)\) small enough
for the Schur margin. The required higher normalized derivatives have
the same upper bounds, by B.1 and C.2.

Now suppose \(z=a/l\ge\zeta(b)\), using l equal to the longest triangle
side. Choose their common endpoint p as the near x vertex, with the
singleton as the far x vertex, and the other two triangle vertices as y.
All three near widths are l, and the far width is one. The six-column
normalized matrix tends as l tends to zero, in orthonormal near and far
frames, to \[
 \mathcal M=\begin{pmatrix}A&sB\\ C&tB\end{pmatrix},\qquad s,t\in\{-1,1\}.
\] A and C are the signed Euclidean transverse projectors divided by the
normalized lengths z and 1, and B is the e\^{}r-normalized distant
transverse block at p, of rank two and two nonzero singular values at
least 2. The convergence is uniform for r\(\ge b/2\): the near blocks
follow from B.1 and the difference of the far blocks is \(O_b(l)\) by
the uniformly bounded normalized higher mixed derivatives in C.2.
Distance changes of r by \(O(l)\) and frame changes by \(O(l)\) cause
the same size error. Normalize using the actual distance at p in this
argument, which is within a bounded amount of the chosen center r.

The row subtraction \(T:(y_1,y_2)\mapsto(y_1,y_2-ts y_1)\), of norm at
most 2, removes the common distant column from the lower block. Its
remaining near block has second singular value at least 5/21 by the
signed-projector estimate (B.4) (up to sign and row ordering). For
clarity, we obtain a quantitative margin for this full \emph{limiting}
matrix: restrict near columns to two right singular directions of the
difference block and far columns to two right singular directions of B.
For the restricted input (p\textquotesingle,q\textquotesingle) the lower
block of \(T\mathcal M(p',q')\) bounds \(|p'|\) by \(21/5\) times its
norm. The upper block bounds \(|q'|\) by \(\tfrac12(1+(21/5)/\zeta)\)
times the same norm, since \(\|A\|\le1/\zeta\). Hence \[
 \sigma_4(\mathcal M)\ge
 \left[2\left(\tfrac12+\tfrac{21}{5}(1+\tfrac1{2\zeta})\right)\right]^{-1}>0. \tag{C.8}
\] This is a subspace estimate, not the assertion that a predetermined
4-by-4 minor is invertible everywhere. By the singular-value bound and
Cauchy-Binet, one of the finitely many four-by-four minors has a
positive margin; in selecting columns one may retain two near and two
far columns. Indeed the exterior product of the two selected near and
far singular-vector columns has norm bounded below, and its expansion in
the coordinate-column exterior basis uses only such mixed choices. There
are finitely many terms with bounded coefficients. Selecting a row minor
in that exterior vector and using bounded matrix entries yields a
uniform inverse bound for the selected square. This choice preserves two
distinct column scales. Choose the maximum triangle diameter
sufficiently small after fixing \(\zeta\) and b to absorb the uniform
perturbation, then a sufficiently small cell width factor to preserve
the margin on the convex enlarged box. The gain is
\((1+nl)^{-1}(1+nle^{-r})^{-1}\), equivalent within a fixed factor to
the gain of the noncomparable case, \((1+na)^{-1}(1+nle^{-r})^{-1}\).
Both cases have uniform higher mixed derivatives and thus satisfy C.2.
The interior volume times inverse distance is \(a^3l^3/(al^2)=a^2l\),
leaving the factor \(ae^r\) after extracting \(n^{-2}\). This uses the
same new explicit triangle difference bound as Appendix B, now with a
normalized far column that remains bounded down to the ideal limit. All
thresholds are chosen independently of n and the exterior radius.

For 2+1+1+1 take any singleton as anchor; use the other two singleton
net centers U,V and the short-pair center s. Order U,V so that
\(r_U=d(s,U)\ge r_V=d(s,V)\), let b\textquotesingle=d(U,V), and put
\(w=e^{\max(0,b'-r_U)}\). By the triangle inequality
\(1\le w\le e^{r_V}\) and \(w\le e^{b'/2}\). Put x=(p,U), y=(q,V) for
the short pair p,q; widths on x are a,1 and on y are a/w,1, times h.
With the two column scales \(na/w,ne^{-b'}\), the normalized diagonal
transverse blocks have uniformly bounded inverses. The upper-right cross
block is \(O_b(a e^{b'-r_U}/w)=O_b(a)\), the lower-left
\(O_b(w e^{-r_V})=O_b(1)\). Their product is sufficiently small after
choosing the interior diameter small. The higher derivatives obey the
same bounds by the endpoint formulas. C.2 gives the gain
\((1+na/w)^{-1}(1+ne^{-b'})^{-1}\). The asymmetric width reduces the
cell volume by \(w^{-3}\) and increases the cell count by at most
\(Cw^3\), since q is constrained to a ball of radius \(O(a)\) about p.
The volume after summation is still \(O(a^3)\). The inverse short
distance costs \(a^{-1}\). Thus the remaining factor is bounded by
\(a w e^{b'}\le a e^{3b'/2}\), as claimed. The orientation choice is
fixed per exterior tuple. The stronger nearest-singleton choice from the
research archive is not needed here.

All these local estimates use only distances bounded away from zero on
each scaled box, and normalized amplitude derivatives: exterior
inverse-sinh and offset derivatives are covered by C.2, interior ones by
B.1. The local matrices were obtained at centers and their averaged
margins preserved by uniform small boxes. Fixed net-cell refinements,
all dyadic partitions, and normalized derivative bounds are justified by
C.2 and B.4. The interior scales have a common fixed upper bound, so
each table entry without its exponential penalty is dyadically summable.
The 3+1+1 penalty is a single center path with coefficient 1, and the
2+1+1+1 penalty is one with coefficient 3/2; all other patterns have no
penalty. With repeated labels at their center, C.1 applies unchanged.
C.2\textquotesingle s local gain, the table, and (C.2)\textquotesingle s
tree summation (i.e. the displayed counting inequality in C.1) give a
common signed tail \(C_b n^{-12}(1+T)e^{-T/2}\) on every small-cluster
pattern. In the absence of a penalty the stronger exponent 2 is
available, and for the penalty 1 the exponent is 1; these improvements
are not needed. The dependence of the sufficiently small interior
threshold on the fixed exterior threshold is essential.

\subsubsection{C.7. Finite distance-band cover and the small-edge
refinement}\label{c.7.-finite-distance-band-cover-and-the-small-edge-refinement}

Choose s0=1/2 and then recursively choose ten positive numbers with
\(s_{j+1}<\min(s_j/16,\delta_*(s_j/2)/2)\), j=0,...,9. They are fixed
once and for all. On \(\Delta\ge1\) at least one of the ten distances is
greater than s0, so at least one of the ten open distance bands
\((s_{j+1},s_j)\) is empty. Join labels whose distances are at most
\(s_{j+1}\). In a connected component a simple path has at most four
edges; the triangle inequality and the empty band force every internal
distance to be at most \(s_{j+1}\). Distances between components are at
least s\_j. There are at least two components. Thus the proper partition
consists of either all singletons or one of the five cluster patterns in
C.6.

Use the following smooth cover instead of a sharp classification. For
each of the 51 proper set partitions P and each band j, form a product
of switches equal to one when all internal distances are at most
\(s_{j+1}\) and all exterior distances at least s\_j, vanishing when an
internal distance is at least \(2s_{j+1}\) or an exterior one at most
\(s_j/2\). Switches are fixed smooth functions of the respective scaled
distances. Of these 510 functions at least one equals one at every point
of \(\Delta\ge1\). Their ordered product-complement partition has exact
sum one there, each support meeting the conditions of C.5 or C.6 with
b=\(s_j/2\). The choice of thresholds is sequential, with no dependence
on growing n or T. Every cutoff is constant near zero in each distance
argument, and all its nonconstant parts lie in fixed positive bands. Its
derivatives are therefore bounded in all cells of C.5 or C.6. In
particular the angular charts used in the separated case preserve the
required derivatives by C.4. When applying an anchor change all the
factors used so far depend only on distances; net and coordinate
partitions are introduced only after that change.

For the tail \(1-\chi_R\) the support has \(\Delta\ge R/\sqrt{10}\), and
its nonconstant part has E comparable to R. All necessary derivatives of
this multiplier in the described cells are uniformly bounded: distance
derivatives are bounded there after rescaling, E is bounded below by R
on the transition, and the derivatives of the Euclidean norm of the
distance vector of order j cost at most a constant times \(E^{1-j}\).
Thus for \(R\ge\sqrt{10}\), applying the preceding estimates to the
finite partition proves the first assertion C, \[
 |A(n,r)-A_{\chi_R}(n,r)|\le C n^{-12}(1+R/\sqrt{10})e^{-R/(2\sqrt{10})}. \tag{C.9}
\] This argument does not require a bound on the growth of the
fixed-radius constant of Appendix B.

For the second assertion take \(w_R\tau_t\) from Section 2 with
R\(\ge4\) and \(0<t\le t_0\), with \(2t_0<\min_j(s_j/2)\). Its support
has \(\Delta\ge4/\sqrt{10}>1\). The all-singleton terms of the finite
cover vanish under \(\tau_t\). On any remaining term a distance at most
2t occurs inside a cluster. On a transition of a factor of \(\tau_t\),
the corresponding distance is comparable to t; the widths of the
incident coordinate cells are no greater than a fixed multiple of that
distance, so all rescaled derivatives of \(\tau_t\) are uniformly
bounded. The remaining factor \(w_R\) has the same derivative bound as
the tail multipliers. Retain the interior scale sums in the C.6 table
instead of summing them without a restriction. With fixed-factor shifts
of dyadic indices, at least one shortest pair scale is at most a
constant times t. For 3+1+1 the factor a is summed over a\(\le t\) and
a\(\le l\), giving at most \(O(t(1+|\log t|))\). For 4+1 inner 3+1 there
are two larger scale indices, giving at most \(O(t(1+|\log t|)^2)\). The
other rows follow from geometric sums or the one-index sum for
a\(\le D\); for ab\textquotesingle/D first sum the other short side up
to D, removing the denominator. More explicitly for t comparable to
\(2^{-k}\) the two sums are \(\sum_{h\ge k}(h+1)2^{-h}=(k+2)2^{1-k}\)
and \(\sum_{h\ge k}\binom{h+2}{2}2^{-h}=(k^2+5k+8)2^{-k}\). Exterior
penalties remain absorbed by (C.2), and this summation is independent of
the internal lengths. This proves \[
 |A_{w_R\tau_t}(n,r)|\le C n^{-12}t(1+|\log t|)^2. \tag{C.10}
\] Both estimates hold uniformly for the stated bounded offsets and the
precise smooth multipliers of the manuscript. Taking finite sums
followed by limits is justified by the absolute envelope in C.1; the
improved powers of n and the small-edge estimate are for signed
integrals only. This completes the internal proof of C. \(\square\)

\textbf{Audit boundary.} The preceding rederivation includes the
geometry and counting of the noncompact net, the separated-quartet
penalties, the four ideal/finite models, a distance-only smooth cover
before anchor changes, and the interior/exterior scale and volume
accounting. It uses Appendix B\textquotesingle s local TT* and interior
K4 proof. The explicit bounds (C.6) and (C.8) concern limiting
normalized matrices, not universal numerical bounds on the physical
Hessian. Numerical thresholds and exponents of the final theorem are not
computed. PREP47 separately records the
distinct-critical/separated-region audit and the B/C audits; none is an
external expert review or formal certification. No physical source or
submission decision is implied.

\subsection{Appendix D. Distinct critical configurations and separated
estimates}\label{appendix-d.-distinct-critical-configurations-and-separated-estimates}

This appendix replaces the remaining inherited determinant, flat
critical classification and separated-estimate hypotheses in Candidate R
v0.4.0 by explicit internal arguments. Appendices B and C are not
re-audited here. All leading edge labels are equal; offsets of absolute
value at most 1/4 are placed in the amplitude. The rank proof does not
decide existence of full-span hyperbolic stationary configurations. This
is not an independent referee report.

\subsubsection{D.1. The collinear determinant via a two-root forest
polynomial}\label{d.1.-the-collinear-determinant-via-a-two-root-forest-polynomial}

Order the five distinct positions by indices 0,...,4, with an arbitrary
fixed anchor among them. Write \(z_0<\cdots<z_4\), gaps \(a,b,c,d>0\),
and \(G=a+b+c+d\). Here \(z\) is a real line coordinate in the Euclidean
problem, and \(z_i=e^{2t_i}\) in the hyperbolic problem with arclength
coordinates \(t_i\). Let \(d^z_{ij}=z_j-z_i\) for i\textless j. Set \[
 W_{ij}=\sigma_{ij}/d^z_{ij},\qquad
 L_{ij}=-W_{ij}\ (i\ne j),\qquad L_{ii}=\sum_{j\ne i}W_{ij},
\] using symmetric extensions. The necessary and sufficient longitudinal
stationary conditions are \[
 \sum_{j>i}\sigma_{ij}-\sum_{j<i}\sigma_{ji}=0\quad(i=0,\dots,4).
\] Consequently \(L\mathbf1=Lz=0\). Let \(Q=L[1,2,3;1,2,3]\). We now
compute det Q by a polynomial identity, not by checking particular gaps.

Let E be the ten lexicographically ordered edges
(01,02,03,04,12,13,14,23,24,34), and U be the 3-by-10 oriented incidence
matrix with rows 1,2,3; an edge i\textless j has column \(e_i-e_j\)
before deleting rows 0 and 4. Then \(Q=U\operatorname{diag}(W)U^T\).
Cauchy--Binet gives \[
 N_\sigma:=\Big(\prod_{e\in E}d^z_e\Big)\det Q
 =\sum_{\substack{S\subset E\\|S|=3}} (\det U_S)^2
 \Big(\prod_{e\in S}\sigma_e\Big)\Big(\prod_{e\notin S}d^z_e\Big). \tag{D.1}
\] An incidence minor is zero if S has a cycle, or if a connected
component has neither deleted root. Otherwise S is a forest of two
components with one deleted root in each. Repeatedly removing an
unrooted leaf then gives determinant ±1. Conversely these are precisely
the nonzero minors. Enumerating the 120 triples gives 50 such forests.
Thus (D.1) is a homogeneous integer polynomial of degree seven,
containing no denominators.

Below each string is the sign vector in the edge order E. In the
denominator, a string such as \texttt{abc} denotes the sum a+b+c, and a
comma denotes multiplication of those sums. This table gives the 12
balanced patterns with first sign positive; the other 12 are their
negatives, and det Q changes sign under total sign reversal. Each row
states \(\det Q=kG^j/\prod_{s\in D}s\).

\begin{longtable}[]{@{}lrrl@{}}
\toprule\noalign{}
pattern & k & j & denominator factors D \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\texttt{+-\/-+-++-\/-\/-} & 2 & 2 & a, ab, bcd, c, d \\
\texttt{+-\/-++-++-\/-} & -2 & 2 & a, abc, bcd, c, cd \\
\texttt{+-\/-+++-\/-+-} & 2 & 1 & ab, bc, bcd, c \\
\texttt{+-\/-+++-+-+} & -2 & 1 & abc, b, bcd, c \\
\texttt{+-+-\/-++-\/-+} & -2 & 2 & a, ab, bc, cd, d \\
\texttt{+-+-+-+-+-} & -2 & 1 & abc, b, bc, cd \\
\texttt{+-+-+-++-+} & 2 & 2 & ab, abc, bc, bcd, cd \\
\texttt{+-+-++-\/-++} & -2 & 1 & a, bc, c, cd \\
\texttt{++-\/-\/-++-+-} & 2 & 2 & ab, abc, b, bcd, d \\
\texttt{++-\/-\/-+++-+} & -2 & 1 & ab, b, bc, d \\
\texttt{++-\/-+-+++-} & -2 & 2 & a, abc, b, cd, d \\
\texttt{++-\/-++-+++} & 2 & 1 & a, b, c, d \\
\end{longtable}

For reproducibility, an explicit coefficient algorithm for the table is
the following. Enumerate all ten signs, retain those satisfying the five
displayed balances, and retain the first-sign-positive half. Start N=0.
For each of the 120 triples of edges calculate the 3-by-3 integer minor
of U by its six permutation terms. If nonzero, add the signed product of
the seven complementary linear sums to N. Expand these products in the
monomial basis of degree seven in a,b,c,d. For each row of the table,
multiply its numerator by all ten linear factors except its listed
denominator factors, and compare coefficients. This gives an exact
equality of integer polynomials. The companion
\texttt{verify\_stationary.py} implements (D.1), independently factors
each numerator by monic linear polynomial division, and checks all 24
identities by coefficient equality, then compares the results to the
historical PREP02 table. The finite algebra is an exhaustive symbolic
identity check, not inference from numerical samples. The forest method
is related to the earlier forest expansion; the implementation is
distinct from PREP02\textquotesingle s row-clearing producer. No
priority claim about that method is made.

Each denominator has j+3 factors, all at most G. Therefore \[
 |\det Q|\ge 2/G^3>0. \tag{D.2}
\] For \(g=\min(a,b,c,d)\), the row-sum norm of Q is at most 6/g, and
hence each nonzero eigenvalue of Q has absolute value at least
\(g^2/(18G^3)\). This is a quotient-coordinate estimate, not a numerical
bound for a general physical Hessian. Since L has two independent kernel
vectors and Q is nonsingular, rank L=3 and its kernel is exactly
span(1,z).

In Euclidean space the longitudinal Hessian is zero. Each of the two
transverse blocks is L restricted by removing the anchor row and column,
with rank three: extend an anchored kernel vector by zero at the anchor;
the remaining possible component of Lv vanishes by orthogonality to 1.
The restriction of the two-dimensional affine kernel to zero at the
anchor is one-dimensional. This gives total rank six in 12 free real
coordinates.

In hyperbolic space write \(X_i=(\cosh t_i,\sinh t_i,0,0)\). A geodesic
variation with initial velocity
\(l_i(\sinh t_i,\cosh t_i,0,0)+(0,0,y_i)\) gives \[
 \dot C_{ij}=\sinh(t_j-t_i)(l_j-l_i),\qquad
 \ddot C_{ij}=C_{ij}[(l_i-l_j)^2+|y_i|^2+|y_j|^2]-2y_i\cdot y_j,
 \quad C_{ij}=\cosh(t_j-t_i).
\] Twice differentiating arcosh cancels the longitudinal square, leaving
two copies of the symmetric transverse matrix \(M^h\) with entries
\(M^h_{ij}=-\sigma_{ij}\operatorname{csch}|t_j-t_i|\) off the diagonal
and \(M^h_{ii}=\sum_j\sigma_{ij}\coth|t_j-t_i|\). With
\(D=\operatorname{diag}(\sqrt{z_i})\), the stationary balances give
\(M^h=2DLD\), by the hyperbolic function identities. Its rank is three
and kernel is span(cosh t,sinh t). Translate t so that the anchor has
t=0. An anchored kernel vector extends by zero at the anchor, and its
possible remaining image component vanishes by orthogonality to cosh t
(which equals 1 there). The anchored transverse block has rank three.
Thus the full anchored Hessian has rank six also in this case. All
computations are Hessians, not the half-Hessian coefficient of a
quadratic expansion.

\subsubsection{D.2. Exclusion of noncollinear flat critical
points}\label{d.2.-exclusion-of-noncollinear-flat-critical-points}

The anchored phase is \(\sum_{i<j}\sigma_{ij}|x_i-x_j|\), and all five
force equations follow from translation invariance. If the affine span
is a plane, four signed unit tangent vectors at each vertex sum to zero.
Four unit vectors in a plane with zero sum form two opposite pairs: if
the first two sum to a nonzero vector, the unordered pair giving that
sum is uniquely determined by its midpoint and perpendicular difference;
the other two give its negative. If the first sum is zero the result is
immediate. Hence every incident line at each vertex must carry at least
one other incident edge. A finite noncollinear planar set has an
ordinary line. For completeness, minimize the positive distance h of a
point P to a line through two other points. If that line contains three
or more points, choose A and B on the same closed side of the
perpendicular foot O, B farther from O than A. Then
\(0<\operatorname{dist}(A,PB)=h|AB|/\sqrt{h^2+|OB|^2}<h\), a
contradiction. The endpoint of an ordinary line cannot satisfy the pair
property. This excludes the noncollinear planar case.

For affine dimension three let L be the Euclidean signed stress matrix,
with off-diagonal \(-\sigma_{ij}/|x_i-x_j|\) and zero row sums. It
annihilates both 1 and the three coordinate columns. Its off-diagonal
entries are nonzero, so rank L=1 and \(L=\tau aa^T\), \(\tau\ne0\),
\(a_i\ne0\), \(\sum a_i=0\), \(\sum a_i x_i=0\). Thus
\(|x_i-x_j|=1/(|\tau a_i a_j|)\). Put \(b_i=1/a_i\), \(B=\sum b_i\). The
equality \(\sum_j a_j |x_i-x_j|^2=\sum_j a_j|x_j|^2\) implies \[
 (B-b_i)b_i^2=Q_0\quad\hbox{independent of i},\qquad \sum_i1/b_i=0.
\] The nonzero b\_i are roots of \(u^3-Bu^2+Q_0\); at least one is
positive and one negative. If Q\_0=0 there is at most one nonzero root,
impossible. With two distinct roots normalize one to 1; if its
multiplicity is m, the other is v=−(5−m)/m, and B=m+(5−m)v. The four
values of \((B-1)-(B-v)v^2\) for m=1,...,4 are 160, −5/4, −10/27, 5/2,
none zero. With three distinct roots u,v,w, Vieta gives u+v+w=B and
uv+uw+vw=0. Two extra multiplicities are either both on one root,
forcing that root zero, or on two roots, forcing their sum zero and then
their product zero. Both contradict nonzero roots. Thus all distinct
Euclidean critical points are collinear and have rank six by D.1.

\subsubsection{D.3. Hyperbolic critical rank: a direct diagonal-stress
derivation}\label{d.3.-hyperbolic-critical-rank-a-direct-diagonal-stress-derivation}

Let \(J=\operatorname{diag}(-1,1,1,1)\), \(X=(X_0,\ldots,X_4)\) be
future unit hyperboloid columns, and \(G_{ij}=-X_i^TJX_j\). All five
gradients vanish at an anchored critical point: differentiate diagonal
isometry invariance along arbitrary Killing fields, whose values at the
anchor span its tangent space. Rank X=2 gives the geodesic case of D.1.
Rank X=3 gives a totally geodesic plane; the unit-vector argument in
D.2, in the Klein chart, excludes this case. Rank one cannot contain
distinct future unit vectors.

For rank X=4 put \[
 L_{ij}=-\sigma_{ij}/\sinh d_{ij},\quad L_{ii}=\sum_{j\ne i}\sigma_{ij}\coth d_{ij}.
\] The gradient of distance is \((G_{ij}X_i-X_j)/\sinh d_{ij}\) at
vertex i, so XL=0. Therefore \(L=\tau aa^T\) where \(\tau\ne0\),
\(a_i\ne0\), Xa=0. The Gram equation is Ga=0, and \(G_{ij}^2=1+p_ip_j\)
off diagonal, with \(p_i=1/(|\tau|a_i^2)>0\).

Let V be in the anchored Hessian kernel, so V vanishes at the anchor.
Differentiate the diagonal isometry identity: all gradients at the base
point vanish and their derivatives at free vertices are zero, hence the
anchor derivative also vanishes. Consequently the ambient equation is
\(VL+X\dot L=0\). For every p perpendicular to a,
\(\dot Lp\in\operatorname{span}(a)\); symmetry gives
\(\dot L=ab^T+ba^T\) for a unique b. Write \(u_i=b_i/(\tau a_i)\).
Off-diagonal differentiation gives \[
 \dot d_{ij}=-\tanh(d_{ij})(u_i+u_j).
\] Instead of differentiating the Gram equation, differentiate the
diagonal entries of L directly. Since
\(\sigma_{ij}=-\tau a_i a_j\sinh d_{ij}\), we obtain \[
 2\tau a_i^2u_i=\dot L_{ii}
 =-\sum_{j\ne i}\sigma_{ij}\operatorname{csch}^2(d_{ij})\dot d_{ij}
 =-\tau\sum_{j\ne i}\frac{a_i a_j}{G_{ij}}(u_i+u_j).
\] Thus \(Mu=0\) with \[
 M_{ij}=a_i a_j/G_{ij}\ (i\ne j),\qquad
 M_{ii}=2a_i^2+\sum_{j\ne i}a_i a_j/G_{ij}. \tag{D.3}
\] This is an alternate derivation of the matrix in PREP42 and does not
use the variation of the Gram kernel.

If M had rank at most one, its nonzero off-diagonal entries and
four-distinct-index minors would imply \(G_{ij}G_{kl}=G_{ik}G_{jl}\).
Squaring and subtracting yields exactly \((p_i-p_l)(p_j-p_k)=0\). Hence
two disjoint unequal pairs cannot occur. If two values differ, all
remaining three are equal, and at least one of the chosen two equals
that common value, else there would be two disjoint unequal pairs. Thus
at least four p\_i are equal (including the case of all five equal). If
\(|a_i|=|a_j|\), the difference of the i,j rows of Ga=0 gives
\((1-G_{ij})(a_i-a_j)=0\), since the remaining Gram entries are equal.
Equal absolute values therefore have equal signed values. All five equal
is impossible because Ga=0 and the Gram entries are positive. Four equal
values can be written A and the fifth −RA with R\textgreater0. Let
c\textgreater1 be their internal Gram entry and d\textgreater1 the cross
entry. The two kernel equations give R=4d and 1+3c=Rd. The stress
relation gives \(d^2-1=(c^2-1)/R^2\). Combining them yields both
\(R^2=4(1+3c)\) and \(R^2=4(c+1)/3\), which contradict c\textgreater1.
Hence rank M≥2.

The distance derivative of a Hessian-kernel vector is determined by u in
a subspace of dimension at most three. The kernel of the distance
derivative itself has exactly dimension three in the anchored tangent
space: if all distances have zero derivative, \(X^TJV+V^TJX=0\) (also on
the diagonal by the tangent condition). Multiplication by a gives Va=0,
since X has full row rank. Hence V=KX for a unique linear K, and the
same equation gives \(K^TJ+JK=0\). Vanishing of V at the anchor leaves
precisely its three infinitesimal rotations, and the converse holds.
Therefore the anchored Hessian kernel has dimension at most six, proving
rank≥6. No full-span stationary point is asserted to exist, and no
full-span exclusion is needed for this estimate. This proof also avoids
the earlier auxiliary 1+4 versus 2+3 sign classification.

\subsubsection{D.4. Quantitative separated-region
bounds}\label{d.4.-quantitative-separated-region-bounds}

Here and below exponents are finite existence exponents, not numerical
values of an effective quantifier-elimination algorithm. For fixed T and
a physical annulus E comparable to η, 0\textless η≤T, write \[
 X_\eta(v)=(\sqrt{1+\eta^2|v|^2},\eta v),\qquad \lambda=n\eta,\quad v_{\mathrm{anchor}}=0.
\] The shell lies in a fixed ball depending on T and the comparison
constants, since d(o,X)=arsinh(η\textbar v\textbar). For two points
write F(v)=sqrt(1+η²\textbar v\textbar²),
\(b=(|v|^2-|w|^2)/(F(v)+F(w))\), and \(q^2=|v-w|^2-\eta^2 b^2\). The
identity \(\cosh d=1+\eta^2 q^2/2\) yields \[
 d/\eta=2\operatorname{arsinh}(\eta q/2)/\eta,\qquad
 \eta/\sinh d=1/(q\sqrt{1+\eta^2 q^2/4}).
\] At η=0 use the continuous flat extension. On the ball, the Lipschitz
constant of F is at most \(\eta^2 B/\sqrt{1+\eta^2B^2}\); thus
\(q^2\ge |v-w|^2/(1+T^2B^2)\). Also d≤η\textbar v-w\textbar.
Positive-order derivatives of d/η with respect to the spatial variables
v,w are semialgebraic, starting from
\(\partial_v q/\sqrt{1+\eta^2q^2/4}\); every fixed positive spatial
derivative order has a reciprocal-power bound when
\textbar v-w\textbar≥ε. The parameter η is held fixed in these
derivatives; no corresponding assertion about η derivatives is required.
The density \(1/F\) and inverse-sinh factors have analogous bounds.
Offset phases have these bounds as smooth amplitudes, by repeated
differentiation, because offsets are bounded. All formulas hold
uniformly including η=0 in the derivatives of the rescaled phase.

Use the positive function \[
 f=|\nabla\Phi|^2+\sum_{|I|=|J|=6}(\det H[I,J])^2,
\] where H is the coordinate Hessian of the rescaled signed leading
phase. It is positive at noncritical points because of the first term
and at critical points by D.1--D.3 and congruence under the coordinate
map. Include the Euclidean η=0 case. For a fixed algebraic enclosing
ball, let
\(\mathcal K_\epsilon=\{(v,\eta):0\le\eta\le T,\ |v_i|^2\le B^2,\ |v_i-v_j|^2\ge\epsilon^2\ (i<j),\ v_{\rm anchor}=0\}\),
and include the finite sign set. Define
\(m(\epsilon)=\min(1,\min_{\mathcal K_\epsilon,\sigma} f)\), with value
1 if the set is empty. This minimum is positive. The physical shell lies
inside this larger domain; no shell condition involving asinh is imposed
in its semialgebraic definition. Its graph as a function of
ε\textgreater0 is semialgebraic by Tarski--Seidenberg (express the
minimum with an existential attaining point and the universal lower
bound). Here we use the standard real quantifier-elimination theorem,
not any numerical elimination. To see the needed power bound explicitly,
take a finite Boolean polynomial description of the graph. Every point
on it lies in the zero set of some nonzero defining polynomial: off all
zero sets the signs are locally constant and the graph would have
interior. Multiply those nonzero polynomials and remove its common
powers of the value variable. The resulting polynomial has a nonzero
constant coefficient in that variable, say p(ε). For ε small,
\(|p(\epsilon)|\ge c\epsilon^k\), whereas at the graph the sum of all
positive powers of the value variable is bounded by a fixed multiple of
the value (which lies in (0,1{]}). Thus the minimum is at least
c\textquotesingle ε\^{}k. Enlarge the constants on the remaining compact
ε range. This proves the asserted reciprocal-power margins for either
the gradient or the sixth singular value of H (use the upper norm bound
and the product bound for a nonzero minor). Because H is symmetric, a
six-dimensional eigenspace selection at the representative point
provides an invertible restriction, not just a rectangular minor.

For the corresponding exterior domain take physical spatial coordinates
(η=1) and \(0<t\le t_0\), \(|x_i|\le2/t\), \(|x_i-x_j|\ge t/2\)
including the anchor. The preceding q identity now gives
\(\cosh d-1\ge ct^4\). The same argument with the compact parameter set
for each t proves a reciprocal-power lower bound in t; graph
semialgebraicity does not require the full family to be bounded as t→0.
Positive-order derivatives of d, the density and inverse-sinh factors
have reciprocal-power bounds by their explicit rational square-root
expressions. The support of \(w_R(1-\tau_t)\), with \(2R\le\log(1/t)\),
has \(|x_i|\le\sinh(2R)<1/t\) and \(|x_i-x_j|\ge d_{ij}\ge t\), leaving
a margin inside the displayed domain. The derivatives of its cutoff
factors are polynomially controlled: E≥4 on the nonconstant exterior
support, R≥4, and the separated d derivatives and the 1/t factors
account for the losses. Its volume is polynomial in 1/t. No
radius-dependent finite-T bound is used at growing R.

For either domain let ε denote the small parameter (t in the exterior),
and partition by a fixed-shape smooth grid of mesh c ε\^{}L with L large
enough. The derivative bounds ensure each enlarged cell and its convex
hull stay separated and that the gradient, or the selected six-direction
Hessian restriction, stays within half its representative lower margin.
The number of cells and cutoff derivative norms are reciprocal powers,
also in the exterior. Rotated eigendirections are fixed within each
cell. Nonstationary cells give λ\^{}\{-3\} by three integrations by
parts using the gradient field, with reciprocal-power constants. In the
exterior use λ=n.

For Hessian cells freeze the remaining six variables p. If
\(I(p)=\int e^{i\lambda\phi(z,p)}a(z,p)dz\), z∈R\^{}6, then Fubini gives
\[
 |I(p)|^2=\int dh\int dz\ e^{i\lambda[\phi(z+h,p)-\phi(z,p)]}a(z+h,p)\overline{a(z,p)}.
\] For nonzero h on the product support, the difference gradient is the
average Hessian on the segment applied to h. The average is within half
the least singular value of the fixed representative block, so its
magnitude is at least c ε\^{}L\textquotesingle\textbar h\textbar. Higher
positive-order derivatives of the difference are bounded by reciprocal
powers times \textbar h\textbar, by the mean value theorem on that
convex cell. Divide by \textbar h\textbar{} and integrate by parts seven
times, or use the direct amplitude bound when λ\textbar h\textbar≤1. The
inner integral is at most a reciprocal-power constant times
min(1,(λ\textbar h\textbar)\^{}\{-7\}). Compactly supported smooth local
weights remove boundary terms. Its h integral in R\^{}6 is
O(λ\^{}\{-6\}); take the square root and integrate p over its bounded or
polynomial-volume range. Summation over the polynomial number of cells
preserves a finite reciprocal-power loss. This is an averaged-margin
proof; pointwise invertibility alone is not used.

Finally the ten sine factors expand into 1024 modes, with common
spectral denominator O(n\^{}\{-10\}); in rescaled variables the density
contributes η\^{}\{12\}, and ten inverse sinh factors contribute
η\^{}\{-10\}. The remaining rescaled amplitudes (including smooth
separation cutoffs and bounded offsets) have the fixed-order
reciprocal-power derivative bounds already proved. Thus the net factor
is O(n\^{}\{-12\}λ²), and the λ\^{}\{-3\} gain proves \[
 |A_{\mathrm{sep}}(n,\eta,\epsilon)|\le C_T n^{-12}\epsilon^{-P_0}\lambda^{-1}.
\] On the exterior the analogous prefactor is O(n\^{}\{-10\}), giving \[
 |A_{w_R(1-\tau_t)}(n,r)|\le C n^{-13}t^{-P}.
\] The cutoff amplitudes are controlled by a fixed finite spatial
seminorm of order high enough for the seven integrations by parts and
the localizations just used. This order need not equal the C\^{}6 order
displayed in Appendix B. The fixed smooth cutoffs of Sections 1--5
satisfy it uniformly in their rescaled cells. The exponents P\_0,P≥1
absorb all fixed-order derivative and localization losses. They need not
be equal. Both estimates are uniform for bounded offsets and the fixed
smooth cutoff families of Sections 4--5. This supplies the
separated-region estimates used there without requiring a numerical
exponent or a uniform estimate for sharp cutoffs. □

\subsection{References}\label{references}

{[}1{]} J. C. Baez, J. D. Christensen and G. Egan, \emph{Asymptotics of
10j symbols}, Classical and Quantum Gravity 19 (2002), 6489--6513. DOI:
\url{https://doi.org/10.1088/0264-9381/19/24/315}. arXiv:
\url{https://arxiv.org/abs/gr-qc/0208010v3}.

{[}2{]} L. Freidel and D. Louapre, \emph{Asymptotics of 6j and 10j
symbols}, Classical and Quantum Gravity 20 (2003), 1267--1294. DOI:
\url{https://doi.org/10.1088/0264-9381/20/7/303}. arXiv:
\url{https://arxiv.org/abs/hep-th/0209134v4}.

{[}3{]} J. W. Barrett and C. M. Steele, \emph{Asymptotics of
relativistic spin networks}, Classical and Quantum Gravity 20 (2003),
1341. DOI: \url{https://doi.org/10.1088/0264-9381/20/7/307}. arXiv:
\url{https://arxiv.org/abs/gr-qc/0209023v3}.

{[}4{]} J. D. Christensen, \emph{Finiteness of Lorentzian 10j symbols
and partition functions}, Classical and Quantum Gravity 23 (2006). DOI:
\url{https://doi.org/10.1088/0264-9381/23/5/013}. arXiv:
\url{https://arxiv.org/abs/gr-qc/0512004}.

{[}5{]} A. Sadahiro, \emph{Smooth full-collision asymptotics and
separated collision estimates for Lorentzian 10j integrals}, Hexagon
preprint, version 1, 6 December 2026.
\url{https://hexagonmath.org/2612.00603v1}.

\end{document}